\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Hopf-Reeb folding: an explicit framed integrable homotopy over SO(3) and a non-Riemannian Gamma3+-structure on S4},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={Haefliger structure, framed foliation, Hurder-Vogt problem, Hopf fibration, Pontryagin class}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\eps}{\varepsilon}

\title{\vspace{-2em}\bfseries\LARGE Hopf--Reeb folding: an explicit framed integrable\\[3pt]
homotopy over $\SO(3)$ and a non-Riemannian\\[3pt]
$\Gamma_3^+$-structure on $S^4$}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 24 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $M = \SO(3)\times\R^3$, let $\mathcal{F}_0$ be the horizontal product
foliation with leaves $\SO(3)\times\{x\}$, and let $\mathcal{F}_1$ be the
twisted foliation with leaves $\{(A,Ax)\mid A\in\SO(3)\}$, both equipped with
the standard constant normal framing of $\R^3$. We construct an explicit
closed-form $C^\infty$ framed codimension-$3$ foliation $\mathcal{F}$ on
$M\times[0,1]$, everywhere transverse both to the $\R^3$-fibers
$\{A\}\times\{t\}\times\R^3$ and to the slices $M\times\{t\}$, restricting
identically to $\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$ near $t=1$.
In codimension three, this gives an explicit geometric answer to Vogt's
Problem~F.2.2 (the case $n=3$) and answers Hurder's Problems~F.5.4 and~14.4. The construction uses
a smooth line field on $\SO(3)\times(-0.1,1.1)$ that turns the projective
Hopf fibration $\SO(3)\to S^2$ into the product foliation via an exponentially
flat Reeb-type profile, pulled back to a tubular neighborhood of the zero
section, folded by inversion in $\SO(3)$, and extended to $\R^3$ radially.
All estimates are analytic and require no numerical certification or computer
verification, and the construction uses no existence theorems from foliation
theory. As an immediate corollary, pulling back the zero-section structure
along $S^3\to\SO(3)$ and capping with constant maps
on $D_\pm^4$ yields an explicit elementary smooth $\Gamma_3^+$-structure on
$S^4$ with first Pontryagin number $p_1 = \pm 4$, hence non-Riemannian by
Pasternack's vanishing theorem.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $q\ge 2$ and $M = \SO(q)\times\R^q$. Consider two smooth codimension-$q$
foliations on $M$:
\begin{itemize}
\item the horizontal product foliation $\mathcal{F}_0$ with leaves
$\mathcal{L}_0(x) = \SO(q)\times\{x\}$ ($x\in\R^q$), defined by $y=\text{const}$;
\item the twisted graph foliation $\mathcal{F}_1$ with leaves
$\mathcal{L}_1(x) = \{(A,Ax)\mid A\in\SO(q)\}$ ($x\in\R^q$), defined by
$A^{-1}y=\text{const}$.
\end{itemize}
Both $\mathcal{F}_0$ and $\mathcal{F}_1$ are transverse to the $\R^q$-fibers
$\{A\}\times\R^q$ and carry the same constant vertical normal framing
$(\partial_{y_1},\dots,\partial_{y_q})$ of $T^{\mathrm{vert}}M\cong N\mathcal{F}_t$.
The diffeomorphism $(A,y)\mapsto(A,Ay)$ carries the leaves of $\mathcal{F}_0$
to those of $\mathcal{F}_1$, but rotates the normal framing by $A$.

In the classifying theory of Haefliger structures, write $\Gamma_q^{+,\infty}$
for the \'etale groupoid of germs of orientation-preserving smooth local
diffeomorphisms of $\R^q$, let $\nu_q:B\Gamma_q^{+,\infty}\to B\SO(q)$ be the
normal bundle classifier, and let $F_q = \hofib(\nu_q)$. The twisted germ
$\mathcal{F}_1$ near the zero section represents the canonical frame-orbit
map $\iota_q:\SO(q)\to F_q$. Vogt asked in Rio in 1992 whether $\iota_q$ is
null-homotopic (Problem~F.2.1 in \cite{Langevin}, restated as Problem~14.3
in \cite{Problems}), and posed the companion geometric question
\cite[Problem~F.2.2]{Langevin}:
\begin{quote}
\emph{Give a nice geometric null-concordance of the above framed Haefliger
structures in these cases (i.e.\ for $n=3$ or $4$ -- the case $n=2$ is
relatively easy).}
\end{quote}
(Here $n=q$.) In the same collection, Hurder stated the global fiber-transverse problem
\cite[Problem~F.5.4]{Langevin} (with $V = M = \SO(q)\times\R^q$):
\begin{quote}
\emph{Construct a $C^2$, codimension-$q$ foliation $\mathcal{F}$ on
$V\times[0,1]$ which is everywhere transverse to the fibers of
$V\times[0,1]\to\SO(q)\times[0,1]$, and restricts to $\mathcal{F}_t$ on
$V\times\{t\}$ for $t=0,1$. The existence of such a foliation is known
(abstractly) for $q\le 4$. Even in low dimensions it is an open problem to
produce the concordance $\mathcal{F}$ by an explicit process.}
\end{quote}
In Hurder's 2003 problem set \cite[Problem~14.4]{Problems}, this appears as:
\begin{quote}
\emph{Construct an explicit framed integrable homotopy from $\mathcal{F}_1$
to $\mathcal{F}_0$. That is, give a $C^2$, codimension-$q$ framed foliation
$\mathcal{F}$ on $M\times[0,1]$ which is everywhere transverse to the slices
of $M\times\{t\}$, and restricts to $\mathcal{F}_t$ on $M\times\{t\}$ for
$t=0,1$. The existence of such a foliation is known (abstractly) for
$q\le 4$.}
\end{quote}

Abstract existence of a framed null-concordance is classical for $q=3$:
already Haefliger's $q$-connectivity of $F_q$ \cite{Haefliger} (strengthened
to $(q+1)$-connectivity by Mather and Thurston; see \cite{Thurston} and
\cite[Theorem~3.3]{Flat})
yields $3$-connectivity of $F_3$, which makes $\iota_3:\SO(3)\to F_3$
null-homotopic for dimension reasons ($\dim\SO(3)=3$). Abstract existence is
also known for $q=4$ (as noted in \cite[Problem~F.5.4]{Langevin},
\cite[Problem~14.4]{Problems}, and \cite[Question~9.2]{NY}) and was proved in
codimension five in \cite{KuosaQ5}, with a general connectivity criterion in
\cite{KuosaCrit}. A December 2026 manuscript \cite{Smooth} and its companion
note \cite{Frame} address the smooth Haefliger--Thurston conjecture
abstractly. Those homotopy-theoretic arguments establish existence rather
than exhibiting explicit charts or transition germs.

The purpose of the present paper is to give a completely elementary,
closed-form $C^\infty$ construction in codimension $q=3$, whose estimates are
entirely analytic (requiring no numerical certification or computer
verification) and which uses no existence theorems from foliation theory. Here \emph{explicit} means that every submersion chart and every
transition germ is given in closed form using elementary functions, the
exponential and logarithm on $\SO(3)$ (Rodrigues' formula), $\operatorname{atan2}$,
and the standard flat-ended $C^\infty$ step function $\beta$.

\begin{theorem}\label{thm:main}
Let $M = \SO(3)\times\R^3$, and let $\mathcal{F}_0$ and $\mathcal{F}_1$ be
the horizontal and twisted codimension-$3$ foliations on $M$ equipped with
the standard constant vertical framing of $\R^3$.
\begin{enumerate}
\item For every prescribed radius $\eps>0$, there is an explicit closed-form
$C^\infty$ framed codimension-$3$ foliation $\mathcal{F}_{\mathrm{ball}}$ on
$\SO(3)\times[0,1]\times B_\eps^3(0)$ whose submersion charts satisfy
$D_y F_\alpha\in\GL_3^+(\R)$ everywhere, restricting identically to
$\mathcal{F}_0$ on $\SO(3)\times[0,\frac{1}{16}]\times B_\eps^3(0)$ and to
$\mathcal{F}_1$ on $\SO(3)\times[\frac{15}{16},1]\times B_\eps^3(0)$.
\item Pulling $\mathcal{F}_{\mathrm{ball}}$ back by the $\SO(3)$-equivariant
radial diffeomorphism $\widetilde{\rho}_\eps:\R^3\to B_\eps^3(0)$,
$\widetilde{\rho}_\eps(x) := x/\sqrt{1+|x|^2/\eps^2}$,
yields an explicit closed-form $C^\infty$ framed codimension-$3$ foliation
$\mathcal{F}$ on $M\times[0,1]$ which is everywhere transverse to every
$\R^3$-fiber $\{A\}\times\{t\}\times\R^3$ and hence to every slice
$M\times\{t\}$, carries the standard vertical normal framing globally, and
restricts identically to $\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$
near $t=1$.
\end{enumerate}
Replacing $t$ by $1-t$ gives the framed integrable homotopy from
$\mathcal{F}_1$ to $\mathcal{F}_0$. In particular, in codimension three, Theorem~\ref{thm:main} gives an explicit
geometric form of the answer to \cite[Problem~F.2.2]{Langevin} (the case
$n=3$) and answers \cite[Problem~F.5.4]{Langevin} and
\cite[Problem~14.4]{Problems}.
\end{theorem}

As shown in Proposition~\ref{prop:ehresmann}, any global foliation $\mathcal{F}$
satisfying Theorem~\ref{thm:main}(2) is necessarily \emph{not}
Ehresmann-complete: some smooth paths in $\SO(3)\times[0,1]$ admit leaf lifts
that escape to infinity in $\R^3$ before reaching their endpoints. Note that
Hurder's Problems~F.5.4 and~14.4 impose transversality to the fibers and
slices rather than Ehresmann completeness, and this incompleteness does not
trivialize the problem: as verified in Remark~\ref{rem:affine}, global fiber
charts---and more generally any atlas whose transition germs are affine---are
excluded by the non-trivial homotopy class of $A\mapsto A^{-1}$ in
$[\SO(3),\GL_3^+(\R)]$, so genuine nonlinear transition germs are unavoidable.

Restricting $\mathcal{F}_{\mathrm{ball}}$ to the zero section $y=0$, pulling
back along the universal double cover $S^3\to\SO(3)$, and capping off both
ends with constant maps on $D_\pm^4$ produces an explicit non-Riemannian
Haefliger structure on $S^4$.

\begin{corollary}\label{cor:S4}
There is an explicit closed-form smooth $\Gamma_3^+$-structure
$\mathcal{H}_{S^4}$ on $S^4$ (built from the atlas of Theorem~\ref{thm:main}
together with constant maps on the two hemisphere balls $D_\pm^4$) whose
normal bundle $N\mathcal{H}_{S^4}\to S^4$ has first Pontryagin number
\[
 \langle p_1(N\mathcal{H}_{S^4}), [S^4]\rangle = \pm 4 \ne 0.
\]
Consequently, by Pasternack's vanishing theorem for Riemannian Haefliger
structures \cite{Pasternack,Riemannian}, $\mathcal{H}_{S^4}$ is
non-Riemannian: no $\Gamma_3^+$-structure equivalent (indeed none concordant)
to $\mathcal{H}_{S^4}$ admits a transverse Riemannian metric.
\end{corollary}

Abstract existence of such a $\Gamma_3^+$-structure on $S^4$ is classical:
already Haefliger's $3$-connectivity of $F_3 = \hofib(\nu_3)$ (or Thurston's
$4$-connectivity) implies that
$\pi_4(B\Gamma_3^{+,\infty})\to\pi_4(B\SO(3))\cong\Z$ is surjective.
Corollary~\ref{cor:S4} exhibits a representative in closed form. We emphasize
that $\mathcal{H}_{S^4}$ is a \emph{Haefliger structure}, not a foliation of
$S^4$: any codimension-$3$ foliation on the simply connected manifold $S^4$
has an orientable $1$-dimensional tangent bundle and therefore defines a
nowhere-vanishing tangent vector field, contradicting $\chi(S^4)=2$.

\paragraph{Why codimension three is special.}
In codimension $q=4$, the manifold $\SO(4)$ is diffeomorphic (though not
isomorphic as a Lie group) to $S^3\times\SO(3)$, whose $3$-dimensional
factors $S^3$ and $\R P^3$ have codimension one in
$\R^4$ and admit immersions into $\R^4$ (a method not treated here). Over the
$3$-dimensional base $\SO(3)$ (or its double cover $S^3$) in codimension
three, no closed $3$-manifold immerses in $\R^3$
(Proposition~\ref{prop:nogoA}(1)), ruling out an analogous strategy based on
immersions of the base manifold into $\R^3$. Conversely, the
Hopf--Reeb mechanism of the present paper is specific to $q=3$: a Hopf-type
submersion $\SO(q)\times\R\to\R^q$ has fibers of dimension $\dim\SO(q)+1-q$,
which equals $1$ (a line field) if and only if $q=3$. Moreover,
Proposition~\ref{prop:nogoB} shows that no $1$-dimensional foliation on
$\SO(3)\times[0,1]$ everywhere transverse to all slices can transport the
left-invariant frame to the right-invariant frame, motivating our choice of a
turning line field tangent to $\SO(3)\times\{0\}$ at $\tau=0$.

Our proof of Theorem~\ref{thm:main} is completely self-contained, relies
solely on analytic estimates (requiring no numerical certification or computer
verification), and is independent of \cite{Smooth,Frame}.

\section{Preliminaries, radial extension, and Lie-group differentials}\label{sec:prelim}

\subsection{Framed Haefliger structures and fiber transversality}

A smooth transversely oriented codimension-$3$ \emph{Haefliger structure}
(shortly, a $\Gamma_3^+$-structure, i.e.\ a $\Gamma_3^{+,\infty}$-structure)
on a manifold $X$ is given by an open cover $\{U_\alpha\}$ of $X$, smooth
maps $F_\alpha:U_\alpha\to\R^3$, and transition germ maps
$\gamma_{\beta\alpha}:U_\alpha\cap U_\beta\to\Gamma_3^{+,\infty}$ that are
continuous for the \'etale topology on $\Gamma_3^{+,\infty}$ (equivalently,
near every $p\in U_\alpha\cap U_\beta$, $\gamma_{\beta\alpha}(q)$ is the germ
at $F_\alpha(q)$ of a single orientation-preserving smooth local
diffeomorphism defined on a neighborhood of $F_\alpha(p)$), such that
$F_\beta = \gamma_{\beta\alpha}(p)\circ F_\alpha$ on a neighborhood of $p$
and $\gamma_{\gamma\beta}(p)\circ\gamma_{\beta\alpha}(p)=\gamma_{\gamma\alpha}(p)$
on every triple overlap. Its \emph{normal bundle} $N\mathcal{H}\to X$ is the
oriented rank-$3$ real vector bundle whose continuous transition matrices are
$D\bigl(\gamma_{\beta\alpha}(p)\bigr)(F_\alpha(p))\in\GL_3^+(\R)$. A $\Gamma_3^+$-structure
is \emph{Riemannian} if each chart $F_\alpha$ is endowed with a smooth
Riemannian metric $g_\alpha$ on an open neighborhood $V_\alpha\subset\R^3$ of
$F_\alpha(U_\alpha)$ such that every transition germ $\gamma_{\beta\alpha}(p)$
is the germ of a local isometry $(V_\alpha,g_\alpha)\to(V_\beta,g_\beta)$
(that is, a cocycle with values in the Riemannian groupoid $\mathrm{R}\Gamma_3^+$;
in particular, its classifying map lifts up to homotopy to the Riemannian
Haefliger space $B\mathrm{R}\Gamma_3^+$; see \cite[\S2--\S3]{Riemannian}). When every
$F_\alpha$ is a submersion, the kernel distribution $\ker DF_\alpha$ defines
a genuine smooth codimension-$3$ foliation $\mathcal{F}$ on $X$.

Now let $X = \SO(3)\times[0,1]\times U$, where $U\subset\R^3$ is either
$B_\eps^3(0)$ or $\R^3$, with fiber coordinate $y\in U$. If every chart
$F_\alpha(A,t,y)$ satisfies $D_y F_\alpha(A,t,y)\in\GL_3^+(\R)$ everywhere
on $U_\alpha$, then:
\begin{enumerate}
\item Each $F_\alpha$ is a submersion whose kernel $T\mathcal{F}$ is
transverse to the vertical tangent bundle
$T^{\mathrm{vert}}X = \{0\}\times\{0\}\times\R^3$. Hence $\mathcal{F}$ is
everywhere transverse to every fiber $\{A\}\times\{t\}\times U$.
\item Since $T_p X = T_p\mathcal{F}\oplus T_p^{\mathrm{vert}}X$ and
$T_p^{\mathrm{vert}}X\subset T_p(\SO(3)\times\{t\}\times U)$, the foliation
$\mathcal{F}$ is a fortiori everywhere transverse to every slice
$\SO(3)\times\{t\}\times U$.
\item The vertical tangent bundle $T^{\mathrm{vert}}X$ projects
isomorphically onto the normal bundle $N\mathcal{F} = TX/T\mathcal{F}$
everywhere, providing a global smooth normal framing
$(\partial_{y_1},\partial_{y_2},\partial_{y_3})$ on $N\mathcal{F}$ that
restricts identically to the standard vertical framing at $t=0$ and $t=1$.
\end{enumerate}

\begin{lemma}[Radial pullback]\label{lem:radial}
For any $\eps>0$, the map
\[
 \widetilde{\rho}_\eps:\R^3\longrightarrow B_\eps^3(0), \qquad
 \widetilde{\rho}_\eps(x) := \frac{x}{\sqrt{1+|x|^2/\eps^2}},
\]
is an $\SO(3)$-equivariant orientation-preserving $C^\infty$ diffeomorphism
with inverse $\widetilde{\rho}_\eps^{-1}(y) = y/\sqrt{1-|y|^2/\eps^2}$ and
Jacobian determinant $\det D\widetilde{\rho}_\eps(x) = (1+|x|^2/\eps^2)^{-5/2}>0$.
Pulling back a fiber-transverse framed foliation on
$\SO(3)\times[0,1]\times B_\eps^3(0)$ via $(A,t,x)\mapsto(A,t,\widetilde{\rho}_\eps(x))$
preserves fiber-transversality and both endpoint foliations $\mathcal{F}_0$
and $\mathcal{F}_1$, and the pulled-back foliation carries the standard
vertical normal framing of the source.
\end{lemma}

\begin{proof}
Direct differentiation gives
\[
 D\widetilde{\rho}_\eps(x) = \bigl(1+|x|^2/\eps^2\bigr)^{-1/2}
 \left(I_3 - \frac{x x^\top}{\eps^2 + |x|^2}\right),
\]
whose eigenvalues are $(1+|x|^2/\eps^2)^{-3/2}$ along $\R x$ and
$(1+|x|^2/\eps^2)^{-1/2}$ on $x^\perp$, yielding
$\det D\widetilde{\rho}_\eps(x) = (1+|x|^2/\eps^2)^{-5/2}>0$.
If $F_\alpha(A,t,y)$ has $D_y F_\alpha\in\GL_3^+(\R)$, then
$\widetilde{F}_\alpha(A,t,x) := F_\alpha(A,t,\widetilde{\rho}_\eps(x))$ has
$D_x\widetilde{F}_\alpha = (D_y F_\alpha)\,D\widetilde{\rho}_\eps\in\GL_3^+(\R)$.
At $t=0$ the leaves of $\widetilde{\rho}_\eps(x)=\text{const}$ are
$x=\text{const}$ ($\mathcal{F}_0$), and at $t=1$ the $\SO(3)$-equivariance
$A^{-1}\widetilde{\rho}_\eps(x) = \widetilde{\rho}_\eps(A^{-1}x)$ implies
that the leaves of $A^{-1}\widetilde{\rho}_\eps(x)=\text{const}$ are
$A^{-1}x=\text{const}$ ($\mathcal{F}_1$).
Equip the pulled-back foliation with the normal framing obtained by projecting
the standard vertical coordinate fields $(\partial_{x_1},\partial_{x_2},\partial_{x_3})$
of the source to the normal quotient. In source vertical coordinates, the
literal differential pullback of the target vertical frame is
$D\widetilde{\rho}_\eps(x)^{-1}e_i$; since $D\widetilde{\rho}_\eps(x)$ is
symmetric positive definite with $D\widetilde{\rho}_\eps(0)=I_3$, these two
frames agree identically along the zero section $x=0$ and are canonically
homotopic through positive definite changes of frame
$(1-s)I_3 + s\,D\widetilde{\rho}_\eps(x)^{-1}$. The source vertical framing
restricts identically to the prescribed standard framing on both ends.
\end{proof}

\subsection{Conventions on \texorpdfstring{$\SO(3)$}{SO(3)} and exact exponential differentials}

We identify $\R^3$ with $\so(3)$ via the hat isomorphism $v\mapsto\hat{v}$,
defined by $\hat{v}\,w = v\times w$ for $v,w\in\R^3$, so that
$[\hat{u},\hat{v}] = \widehat{u\times v}$, $\hat{v}^\top = -\hat{v}$,
$A\hat{v}A^\top = \widehat{Av}$ for $A\in\SO(3)$, and
$\hat{v}^3 = -|v|^2\hat{v}$. Let $e_1,e_2,e_3$ be the standard basis of
$\R^3$. On the product $W := \SO(3)\times(-0.1,1.1)$, we use the
left-invariant tangent framing $(A\hat{e}_1,A\hat{e}_2,A\hat{e}_3,\partial_\tau)$,
so a tangent vector $(v,\dot{\tau})\in\R^3\times\R$ at $(A,\tau)$ is the
velocity at $s=0$ of the curve $s\mapsto(A\exp(s\hat{v}),\tau+s\dot{\tau})$.
Equip $W$ with the corresponding left-invariant Riemannian metric making
$(A\hat{e}_1,A\hat{e}_2,A\hat{e}_3,\partial_\tau)$ orthonormal.

For $v\in\R^3$ with $r=|v|$, Rodrigues' formula gives
\begin{equation}\label{eq:rodrigues}
 \exp(\hat{v}) = I_3 + \frac{\sin r}{r}\,\hat{v} + \frac{1-\cos r}{r^2}\,\hat{v}^2,
\end{equation}
where the coefficients extend smoothly across $r=0$ by their power series.
Define the left- and right-trivialized differentials
$\Theta_L(v),\Theta_R(v):\R^3\to\R^3$ of $\exp:\so(3)\to\SO(3)$ by
\[
 \exp(-\hat{v})\,d\exp_{\hat{v}}(\hat{w}) = \widehat{\Theta_L(v)w}, \qquad
 d\exp_{\hat{v}}(\hat{w})\,\exp(-\hat{v}) = \widehat{\Theta_R(v)w}.
\]

\begin{lemma}[Exponential differentials on $\SO(3)$]\label{lem:expdiff}
For every $v\in\R^3$ with $r=|v|$:
\begin{enumerate}
\item $\Theta_R(v) = \exp(\hat{v})\,\Theta_L(v)$,
$\Theta_L(Av) = A\,\Theta_L(v)\,A^\top$ for all $A\in\SO(3)$, and
\[
 \Theta_L(v) = I_3 - \frac{1-\cos r}{r^2}\,\hat{v} + \frac{r-\sin r}{r^3}\,\hat{v}^2,
 \qquad
 \Theta_R(v) = I_3 + \frac{1-\cos r}{r^2}\,\hat{v} + \frac{r-\sin r}{r^3}\,\hat{v}^2.
\]
\item $\det\Theta_L(v) = \det\Theta_R(v) = \dfrac{2(1-\cos r)}{r^2}$, which is
strictly positive for $0\le r<2\pi$.
\item For $0\le r<2\pi$,
\begin{equation}\label{eq:ThetaRinv}
 \Theta_R(v)^{-1} = I_3 - \frac{1}{2}\hat{v} + \lambda(r)\,\hat{v}^2,
 \qquad
 \lambda(r) := \frac{1 - \frac{r}{2}\cot\frac{r}{2}}{r^2}
 \quad\bigl(\lambda(0)=\tfrac{1}{12}\bigr).
\end{equation}
Furthermore, $\kappa(r) := r^2\lambda(r) = 1 - \frac{r}{2}\cot\frac{r}{2}$ is
strictly increasing on $[0,2\pi)$, $\lambda(r)>0$ on $[0,2\pi)$, and
$0\le\kappa(r)<1$ for $0\le r<\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Duhamel's formula for the matrix exponential,
\[
 \exp(-\hat{v})\,d\exp_{\hat{v}}(\hat{w})
 = \int_0^1 \exp(-s\hat{v})\,\hat{w}\,\exp(s\hat{v})\,ds
 = \int_0^1 \widehat{\exp(-s\hat{v})w}\,ds,
\]
so $\Theta_L(v) = \int_0^1 \exp(-s\hat{v})\,ds$ and
$\Theta_R(v) = \exp(\hat{v})\Theta_L(v) = \int_0^1\exp(s\hat{v})\,ds$.
Since $A\hat{v}A^\top = \widehat{Av}$, conjugating the integral gives
$\Theta_L(Av) = A\Theta_L(v)A^\top$, and integrating \eqref{eq:rodrigues}
term by term over $s\in[0,1]$ yields (1).
Since $\hat{v}$ has eigenvalues $0,\pm ir$, the operator
$\Theta_L(v)=\int_0^1\exp(-s\hat{v})\,ds$ has eigenvalues $1$ and
$\frac{1-e^{\mp ir}}{\pm ir}$, whose product is
$\frac{|1-e^{-ir}|^2}{r^2}=\frac{2(1-\cos r)}{r^2}$, proving (2).

For (3), set $A_0 = \frac{1-\cos r}{r^2}$ and $B_0 = \frac{r-\sin r}{r^3}$ for
$r\in(0,2\pi)$, so that $1-r^2 B_0 = \frac{\sin r}{r}$ and
$r^2 A_0 = 1-\cos r = 2\sin^2\frac{r}{2}$. Using $\hat{v}^3 = -r^2\hat{v}$ and
$\hat{v}^4 = -r^2\hat{v}^2$, we expand
\begin{align*}
 (I_3 + A_0\hat{v} + B_0\hat{v}^2)\bigl(I_3 - \tfrac{1}{2}\hat{v} + \lambda\hat{v}^2\bigr)
 &= I_3 + \Bigl(A_0 - \tfrac{1}{2}(1-r^2 B_0) - r^2 A_0\lambda\Bigr)\hat{v} \\
 &\quad + \Bigl(B_0 - \tfrac{1}{2}A_0 + (1-r^2 B_0)\lambda\Bigr)\hat{v}^2.
\end{align*}
Since $\sin r = 2\sin\frac{r}{2}\cos\frac{r}{2}$ and
$\sin r\,\cot\frac{r}{2} = 2\cos^2\frac{r}{2} = 1+\cos r$, substituting
$\lambda = \frac{1-\frac{r}{2}\cot\frac{r}{2}}{r^2}$ gives
\[
 A_0 - \tfrac{1}{2}\frac{\sin r}{r} - \frac{1-\cos r}{r^2}\Bigl(1-\tfrac{r}{2}\cot\tfrac{r}{2}\Bigr)
 = -\frac{\sin r}{2r} + \frac{2\sin^2\frac{r}{2}}{r^2}\cdot\frac{r\cos\frac{r}{2}}{2\sin\frac{r}{2}} = 0
\]
and
\[
 \frac{r-\sin r}{r^3} - \frac{1-\cos r}{2r^2} + \frac{\sin r}{r^3}\Bigl(1-\tfrac{r}{2}\cot\tfrac{r}{2}\Bigr)
 = \frac{r - \frac{r}{2}(1-\cos r) - \frac{r}{2}(1+\cos r)}{r^3} = 0.
\]
Hence \eqref{eq:ThetaRinv} holds for all $r\in(0,2\pi)$, and by continuity
at $r=0$. Finally,
\[
 \kappa'(r) = -\frac{1}{2}\cot\frac{r}{2} + \frac{r}{4\sin^2\frac{r}{2}}
 = \frac{r-\sin r}{4\sin^2\frac{r}{2}} > 0 \qquad (r\in(0,2\pi)),
\]
with $\kappa(0)=0$ and $\kappa(\pi)=1$, so $\kappa(r)>0$ for $r\in(0,2\pi)$
(hence $\lambda(r)>0$ on $[0,2\pi)$ since $\lambda(0)=\frac{1}{12}$) and
$0\le\kappa(r)<1$ for $0\le r<\pi$.
\end{proof}

\subsection{Ehresmann incompleteness}

A smooth foliation $\mathcal{F}$ on $\SO(q)\times[0,1]\times\R^q$ transverse
to the fibers of the projection $\pi:\SO(q)\times[0,1]\times\R^q\to\SO(q)\times[0,1]$
defines a flat Ehresmann connection on $\pi$. It is called
\emph{Ehresmann-complete} if every smooth path $\alpha:[0,1]\to\SO(q)\times[0,1]$
admits a unique smooth horizontal lift $\tilde{\alpha}:[0,1]\to\SO(q)\times[0,1]\times\R^q$
lying in a leaf of $\mathcal{F}$ starting from every point in $\pi^{-1}(\alpha(0))$.

\begin{proposition}[Impossibility of Ehresmann completeness]\label{prop:ehresmann}
For every $q\ge 2$, no Ehresmann-complete smooth foliation concordance
$\mathcal{F}$ on $\SO(q)\times[0,1]\times\R^q$, transverse to the
$\R^q$-fibers, can restrict to $\mathcal{F}_0$ at $t=0$ and $\mathcal{F}_1$
at $t=1$.
\end{proposition}

\begin{proof}
Suppose $\mathcal{F}$ were Ehresmann-complete. Because the base
$\SO(q)\times[0,1]$ deformation retracts onto the slice $\SO(q)\times\{0\}$
where $\mathcal{F}|_{t=0}=\mathcal{F}_0$ is the product foliation with
trivial holonomy, the flat Ehresmann connection has trivial global holonomy.
Consequently, horizontal transport from $(I_q,0)$ to $(A,t)$ is independent
of the path in $\SO(q)\times[0,1]$ and (evaluating along smooth local path
families on contractible neighborhoods) defines a smooth map
$(A,t,c)\mapsto\Phi_{A,t}(c)$ such that $\Phi_{A,t}\in\Diff^+(\R^q)$ for all
$(A,t)$ and $\Phi_{A,0}=\mathrm{id}_{\R^q}$. In particular, $(A,t)\mapsto\Phi_{A,t}$
is continuous in the $C^1_{\mathrm{loc}}$ topology.

For each $c\in\R^q$, the leaf through $(I_q,0,c)$ is the graph
$\{(A,t,\Phi_{A,t}(c))\}$, whose restriction to $t=1$ must lie in a single
leaf $\{(A,Ac')\}$ of $\mathcal{F}_1$. Evaluating at $A=I_q$ gives
$c'=\Phi_{I_q,1}(c)$, so $\Phi_{A,1} = A\circ\psi$ for the fixed
diffeomorphism $\psi:=\Phi_{I_q,1}\in\Diff^+(\R^q)$. Now put
$\Psi_{A,t}(x) := \Phi_{A,t}(\psi^{-1}(x)) - \Phi_{A,t}(\psi^{-1}(0))$, so
$\Psi_{A,t}(0)=0$, $\Psi_{A,0}(x) = \psi^{-1}(x) - \psi^{-1}(0)$ is
independent of $A$, and $\Psi_{A,1}(x) = Ax$. Taking the Jacobian
$D_x\Psi_{A,t}(0)\in\GL_q^+(\R)$ (equivalently, using the standard
linearization retraction $\Diff_0^+(\R^q)\simeq\GL_q^+(\R)\simeq\SO(q)$ via
$s\mapsto s^{-1}\Psi(sx)$) gives a continuous homotopy in $\GL_q^+(\R)\simeq\SO(q)$
from the constant map $D(\psi^{-1})(0)$ to the identity map $A\mapsto A$ of
$\SO(q)$. This contradicts the non-contractibility of $\SO(q)$ for $q\ge 2$.
\end{proof}

\begin{remark}[Unavoidability of nonlinear transition germs]\label{rem:affine}
Even without Ehresmann completeness, no foliation $\mathcal{F}$ satisfying
Theorem~\ref{thm:main}(1) can be defined by an atlas whose transition germs
are all affine (locally constant in $\mathrm{Aff}^+(\R^3)$). Indeed, pulling
back to the universal cover $\widetilde{X} = S^3\times[0,1]\times B_\eps^3(0)$
and developing the locally constant affine cocycle produces a global smooth
submersion $\widetilde{D}:\widetilde{X}\to\R^3$ with
$D_y\widetilde{D}\in\GL_3^+(\R)$ everywhere and an affine monodromy
$T\in\mathrm{Aff}^+(\R^3)$ for the deck transformation
$(u,t,y)\mapsto(-u,t,y)$. On the
collar $t\le\frac{1}{16}$, the lifted leaves $S^3\times[0,\frac{1}{16}]\times\{y\}$
are connected, so $\widetilde{D}(u,t,y) = f_0(y)$ for a local diffeomorphism
$f_0:B_\eps^3(0)\to\R^3$. Since the deck transformation fixes $y$, we have
$T\circ f_0 = f_0$ on an open set, hence $T=\mathrm{id}$ and $\widetilde{D}$
descends to a global submersion $D:\SO(3)\times[0,1]\times B_\eps^3(0)\to\R^3$.
Near $t=1$, $D$ is constant on the connected leaves $\{(A,t,Ax)\}$ of
$\mathcal{F}_1$, so $D(A,1,y) = f_1(A^{-1}y)$ for a local diffeomorphism
$f_1:B_\eps^3(0)\to\R^3$.
Then $(A,t)\mapsto D_y D(A,t,0)\in\GL_3^+(\R)$ is a homotopy from the
constant map $Df_0(0)$ to $A\mapsto Df_1(0)A^{-1}$, contradicting the
non-triviality of $A\mapsto A^{-1}$ in $[\SO(3),\GL_3^+(\R)]$. Since the
radial diffeomorphism $\widetilde{\rho}_\eps$ of Lemma~\ref{lem:radial}
preserves transition germs, the same obstruction applies equally to the
global foliation $\mathcal{F}$ of Theorem~\ref{thm:main}(2).
\end{remark}

\section{The Hopf--Reeb line field on \texorpdfstring{$\SO(3)\times(-0.1,1.1)$}{SO(3) x (-0.1,1.1)}}\label{sec:linefield}

Let $\beta:\R\to[0,1]$ be the standard $C^\infty$ flat-ended step function
\[
 \beta(x) := \begin{cases}
  0, & x\le 0, \\
  \dfrac{e^{-1/x}}{e^{-1/x}+e^{-1/(1-x)}}, & 0<x<1, \\
  1, & x\ge 1.
 \end{cases}
\]
Fix the constant $c_0 := \frac{1}{2}$. (The constant $c_0=\frac{1}{2}$, the
breakpoints $0.1, 0.15, 0.40, 0.5, 0.9$, and the ramp width $0.9-0.5=0.4$ in
$H$ are chosen for definiteness; in particular they satisfy
$0.1 < 0.15 < 0.40 \le 0.5 < 0.9$ and $e^{c_0/(0.40-0.1)} > 1+\frac{2\pi}{3}$
as used in Lemma~\ref{lem:lower}(1).) On $W = \SO(3)\times(-0.1,1.1)$, consider first
the radial Hopf submersion
\[
 G_1:W\longrightarrow\R^3, \qquad G_1(A,\tau) := (1+\tau)^2 A^\top e_1.
\]
Writing $n := A^\top e_1\in S^2$ and differentiating along the curve
$s\mapsto(A\exp(s\hat{v}),\tau+s\dot{\tau})$ yields
$\frac{d}{ds}\big|_0 (A\exp(s\hat{v}))^\top e_1 = -\hat{v}n = n\times v$, so
the left-trivialized differential of $G_1$ is
\begin{equation}\label{eq:DG1}
 DG_1^L(A,\tau)(v,\dot{\tau}) = (1+\tau)^2(n\times v) + 2(1+\tau)\dot{\tau}\,n.
\end{equation}
Since $1+\tau>0$ on $W$, the first term spans $n^\perp$ and the second spans
$\R n$; hence $G_1$ is a submersion of rank $3$ everywhere on $W$ with
$\tau$-independent kernel $\ker DG_1^L(A,\tau) = \R(n,0)$. Introducing
\[
 D_\tau := \mathrm{diag}\bigl(2(1+\tau),\,(1+\tau)^2,\,(1+\tau)^2\bigr),
 \qquad
 Q_0 := \begin{pmatrix}
  0 & 0 & 0 & 1 \\
  0 & 0 & -1 & 0 \\
  0 & 1 & 0 & 0
 \end{pmatrix},
\]
and observing that $Q_0(w,\dot{\tau})^\top = \dot{\tau}e_1 + e_1\times w$
and $Q_0 Q_0^\top = I_3$, we have the exact factorization
\begin{equation}\label{eq:DG1fact}
 DG_1^L(A,\tau) = A^\top D_\tau\, Q_0\,\mathrm{diag}(A,1).
\end{equation}

We now turn the Hopf kernel direction $(n,0)$ smoothly into the vertical
direction $(0,1)=\partial_\tau$ by an exponentially flat profile. Define
$H:(0.1,1.1)\to[0,\infty)$ by
\[
 H(\tau) := \begin{cases}
  e^{c_0/(\tau-0.1)}\,\beta\!\left(\dfrac{0.9-\tau}{0.4}\right), & \tau\in(0.1,0.9), \\[8pt]
  0, & \tau\in[0.9,1.1),
 \end{cases}
\]
and define $a,b:(-0.1,1.1)\to[0,\infty)$ by
\begin{gather*}
 b(\tau) := \begin{cases}
  0, & \tau\le 0.1, \\[4pt]
  \dfrac{(\tau-0.1)^2}{c_0}\,e^{-c_0/(\tau-0.1)}, & \tau>0.1,
 \end{cases}
 \\[6pt]
 a(\tau) := \begin{cases}
  1, & \tau\le 0.5, \\[6pt]
  \beta\!\left(\dfrac{0.9-\tau}{0.4}\right) + \dfrac{(\tau-0.1)^2}{0.4\,c_0}\,\beta'\!\left(\dfrac{0.9-\tau}{0.4}\right), & \tau\in(0.5,0.9), \\[8pt]
  0, & \tau\ge 0.9.
 \end{cases}
\end{gather*}

\begin{lemma}\label{lem:abH}
The functions $a,b$ are $C^\infty$ on $(-0.1,1.1)$, $H$ is $C^\infty$ on
$(0.1,1.1)$, and:
\begin{enumerate}
\item $a(\tau)\ge 0$, $b(\tau)\ge 0$, and $(a(\tau),b(\tau))\ne(0,0)$ for
every $\tau\in(-0.1,1.1)$, with $a(\tau)>0$ for $\tau<0.9$ and $b(\tau)>0$
for $\tau>0.1$. Consequently,
$\theta(\tau) := \operatorname{atan2}(b(\tau),a(\tau))$ is a $C^\infty$
function $(-0.1,1.1)\to[0,\frac{\pi}{2}]$ with $\theta(\tau)=0$ if and only
if $\tau\le 0.1$, $\theta(\tau)=\frac{\pi}{2}$ if and only if $\tau\ge 0.9$,
and $\theta(\tau)\in(0,\frac{\pi}{2})$ for all $\tau\in(0.1,0.9)$.
\item $H(\tau) = e^{c_0/(\tau-0.1)}$ identically on $(0.1,0.5]$, $H'(\tau)<0$
on $(0.1,0.9)$, and
\begin{equation}\label{eq:a_eq_bH}
 a(\tau) = -b(\tau) H'(\tau) \qquad\text{for all }\tau\in(0.1,1.1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Writing $\beta(x) = (1 + e^{g(x)})^{-1}$ on $(0,1)$ with
$g(x) := \frac{1}{x} - \frac{1}{1-x}$, we have
$g'(x) = -x^{-2} - (1-x)^{-2} < 0$ and hence
$\beta'(x) = -g'(x) e^{g(x)}(1+e^{g(x)})^{-2} > 0$ on $(0,1)$.
Since $u\mapsto e^{-c_0/u}$ vanishes to all orders as $u\downarrow 0$, $b$ is
$C^\infty$ across $\tau=0.1$. Since $\beta(s)$ equals $1$ for $s\ge 1$
($\tau\le 0.5$) and $0$ for $s\le 0$ ($\tau\ge 0.9$), with all derivatives
vanishing at $s=0,1$, both $a$ and $H$ are $C^\infty$ across $\tau=0.5$ and
$\tau=0.9$. On $(0.5,0.9)$, both $\beta(s)>0$ and $\beta'(s)>0$, so $a(\tau)>0$
for all $\tau<0.9$, while $b(\tau)>0$ for all $\tau>0.1$; hence
$(a,b)\ne(0,0)$ everywhere and never meets the negative real axis, with
$b=0\iff\tau\le 0.1$ and $a=0\iff\tau\ge 0.9$; since
$\operatorname{atan2}(b,a)=0\iff b=0<a$ and
$\operatorname{atan2}(b,a)=\frac{\pi}{2}\iff a=0<b$, this proves (1).

For (2), write $u=\tau-0.1$ and $s=(0.9-\tau)/0.4$. On $(0.1,0.9)$,
\[
 H'(\tau) = e^{c_0/u}\left(-\frac{c_0}{u^2}\beta(s) - \frac{1}{0.4}\beta'(s)\right) < 0.
\]
Multiplying by $-b(\tau) = -\frac{u^2}{c_0}e^{-c_0/u}$ yields
$-b(\tau)H'(\tau) = \beta(s) + \frac{u^2}{0.4\,c_0}\beta'(s)$, which equals
$1 = a(\tau)$ on $(0.1,0.5]$ (where $\beta(s)\equiv 1$, $\beta'(s)\equiv 0$)
and equals $a(\tau)$ on $(0.5,0.9)$. For $\tau\ge 0.9$, both $a(\tau)$ and
$H'(\tau)$ vanish identically.
\end{proof}

Now define the smooth orthogonal matrix family $C(\theta)\in\SO(4)$ and the
adapted moving frame $\widetilde{F}:W\to\SO(4)$ by
\[
 C(\theta) := \begin{pmatrix}
  \sin\theta & 0 & 0 & \cos\theta \\
  0 & \sin\theta & -\cos\theta & 0 \\
  0 & \cos\theta & \sin\theta & 0 \\
  -\cos\theta & 0 & 0 & \sin\theta
 \end{pmatrix},
 \qquad
 \widetilde{F}(A,\tau) := \mathrm{diag}(A^\top,1)\,C(\theta(\tau))\,\mathrm{diag}(A,1).
\]
Simultaneously permuting rows and columns to $(1,4\,|\,2,3)$ decomposes
$C(\theta)$ into two $2\times 2$ rotation blocks, so $C(\theta)\in\SO(4)$
and therefore $\widetilde{F}(A,\tau)\in\SO(4)$ everywhere on $W$. Notice that
$C(0)$ has first three rows $Q_0$, while $C(\frac{\pi}{2}) = I_4$ so
$\widetilde{F}(A,\tau) = I_4$ identically for $\tau\ge 0.9$.

Write $C_{11}(\theta) = \sin\theta\,I_3 + \cos\theta\,\hat{e}_1$ for the
upper-left $3\times 3$ block of $C(\theta)$. Reading off the rows of
$\widetilde{F}(A,\tau)$ in the left-invariant frame of $W$:
\begin{itemize}
\item Row $4$ of $\widetilde{F}(A,\tau)$ is the unit vector field
\begin{equation}\label{eq:Vtil}
 \widetilde{V}(A,\tau) := \bigl(-\cos\theta(\tau)\,n,\;\sin\theta(\tau)\bigr)
 = -\cos\theta(\tau)\,\hat{e}_1 A + \sin\theta(\tau)\,\partial_\tau,
\end{equation}
where we used $A\hat{n} = A(A^\top\hat{e}_1 A) = \hat{e}_1 A$.
\item Rows $1$--$3$ of $\widetilde{F}(A,\tau)$ form the $3\times 4$ matrix
with orthonormal rows
\begin{equation}\label{eq:Qtil}
 \widetilde{Q}(A,\tau) := \bigl[\,\widetilde{Q}_A(A,\tau)\;\big|\;\widetilde{q}_\tau(A,\tau)\,\bigr]
 = \bigl[\,A^\top C_{11}(\theta(\tau)) A \;\big|\; \cos\theta(\tau)\,n\,\bigr],
\end{equation}
satisfying $[\widetilde{Q}^\top\mid\widetilde{V}] = \widetilde{F}^\top\in\SO(4)$
everywhere on $W$.
\end{itemize}
Let $\mathcal{L}_{\mathrm{cyl}}$ denote the $1$-dimensional oriented smooth
foliation on $W$ spanned by $\widetilde{V}$. At $\tau\le 0.1$ we have
$\widetilde{V} = (-n,0)$ (the Hopf fibers of $G_1$), while for $\tau\ge 0.9$
we have $\widetilde{V} = (0,1) = \partial_\tau$ (the product foliation of
$\SO(3)\times\R$).

\section{The eight-chart oriented atlas via leaf invariants}\label{sec:atlas}

We now exhibit an explicit closed-form $8$-chart oriented $C^\infty$ atlas
for $\mathcal{L}_{\mathrm{cyl}}$ into $\R^3$, proving analytically that every
chart is a submersion with kernel $\R\widetilde{V}$ and positive transverse
orientation $\det(DF_\alpha^L \widetilde{Q}^\top)>0$.

\subsection{Four upper charts on \texorpdfstring{$\SO(3)\times(0.15,1.1)$}{SO(3) x (0.15,1.1)}}

Define the smooth map $F_{\mathrm{top}}:\SO(3)\times(0.15,1.1)\to\SO(3)$ by
\[
 F_{\mathrm{top}}(A,\tau) := \exp\bigl(-H(\tau)\hat{e}_1\bigr)\,A.
\]
To map into $\R^3$, let $\{R_0,R_1,R_2,R_3\}\subset\SO(3)$ be the Klein
four-group of diagonal rotations
\[
 R_0 = I_3, \quad R_1 = \mathrm{diag}(1,-1,-1), \quad
 R_2 = \mathrm{diag}(-1,1,-1), \quad R_3 = \mathrm{diag}(-1,-1,1),
\]
and for each $m\in\{0,1,2,3\}$ let
\[
 W_m := \bigl\{R\in\SO(3) : \tr(R_m^\top R) > -\tfrac{1}{2}\bigr\}, \qquad
 \varphi_m:W_m\longrightarrow\R^3, \quad \varphi_m(R) := \log_{\SO(3)}(R_m^\top R),
\]
where $\log_{\SO(3)}$ is the inverse of $w\mapsto\exp(\hat{w})$ on the open
ball $\{|w|<\pi\}$. On $W_m$ the rotation angle $\alpha$ of $R_m^\top R$
satisfies $1+2\cos\alpha = \tr(R_m^\top R)>-\frac{1}{2}$, hence
$\cos\alpha > -\frac{3}{4}$ and $\alpha < \arccos(-\frac{3}{4}) < \pi$, so
$\varphi_m$ is a smooth diffeomorphism onto an open ball in $\R^3$. Define
the four upper charts on
$U_{\mathrm{top},m} := \{(A,\tau)\in\SO(3)\times(0.15,1.1) : F_{\mathrm{top}}(A,\tau)\in W_m\}$
by
\[
 F_{\mathrm{top},m}(A,\tau) := \varphi_m\bigl(F_{\mathrm{top}}(A,\tau)\bigr)
 \qquad (m = 0,1,2,3).
\]

\begin{lemma}[Upper charts]\label{lem:upper}
The four open sets $U_{\mathrm{top},m}$ ($m=0,1,2,3$) cover
$\SO(3)\times(0.15,1.1)$. On each $U_{\mathrm{top},m}$, $F_{\mathrm{top},m}$
is a smooth submersion with $\ker DF_{\mathrm{top},m} = \R\widetilde{V}$ and
positive transverse orientation
$\det\bigl(DF_{\mathrm{top},m}^L\widetilde{Q}^\top\bigr) > 0$.
\end{lemma}

\begin{proof}
To see that $\{W_m\}_{m=0}^3$ covers $\SO(3)$, represent $R\in\SO(3)$ by a
unit quaternion $\xi\in S^3\subset\HH$ and $R_0,R_1,R_2,R_3$ by the orthonormal
basis $r_0=1, r_1=i, r_2=j, r_3=k$. Since
$\tr(R_m^\top R) = 4\langle r_m, \xi\rangle^2 - 1$ and
$\sum_{m=0}^3\langle r_m, \xi\rangle^2 = |\xi|^2 = 1$, we have
$\max_m \tr(R_m^\top R) \ge 4(\frac{1}{4})-1 = 0 > -\frac{1}{2}$. Thus
$\bigcup_{m=0}^3 W_m = \SO(3)$ and $\bigcup_{m=0}^3 U_{\mathrm{top},m} = \SO(3)\times(0.15,1.1)$.

Along $s\mapsto(A\exp(s\hat{v}),\tau+s\dot{\tau})$, differentiating
$F_{\mathrm{top}}(s) = \exp(-H(\tau+s\dot{\tau})\hat{e}_1)A\exp(s\hat{v})$
at $s=0$ and left-multiplying by $F_{\mathrm{top}}^{-1} = A^\top\exp(H\hat{e}_1)$
(using that $\exp(H\hat{e}_1)$ commutes with $\hat{e}_1$ and
$A^\top\hat{e}_1 A = \hat{n}$) gives
\[
 F_{\mathrm{top}}^{-1}\,dF_{\mathrm{top}}(v,\dot{\tau})
 = \hat{v} - H'(\tau)\dot{\tau}\,\hat{n}
 = \widehat{v - H'(\tau)\dot{\tau}\,n}.
\]
Thus $DF_{\mathrm{top}}^L = [I_3 \mid -H'(\tau)n]$, whose kernel is
$\R(H'(\tau)n,1)$. Since $b(\tau)>0$ for $\tau>0.15$, identity
\eqref{eq:a_eq_bH} gives $\cos\theta + H'\sin\theta = \frac{a+bH'}{\sqrt{a^2+b^2}}=0$
with $\sin\theta>0$, so $\ker DF_{\mathrm{top}} = \R\widetilde{V}$.

Using \eqref{eq:Qtil}, we compute
\[
 DF_{\mathrm{top}}^L\,\widetilde{Q}^\top
 = A^\top C_{11}(\theta)^\top A - H'(\tau)\cos\theta\,nn^\top
 = A^\top\bigl(C_{11}(\theta)^\top - H'(\tau)\cos\theta\,e_1 e_1^\top\bigr)A.
\]
Since the lower-right $2\times 2$ block of $C_{11}(\theta)^\top$ is a rotation
of determinant $\sin^2\theta+\cos^2\theta=1$, we obtain
\[
 \det\bigl(DF_{\mathrm{top}}^L\,\widetilde{Q}^\top\bigr)
 = \sin\theta - H'(\tau)\cos\theta
 = \frac{b(\tau) - H'(\tau)a(\tau)}{\sqrt{a(\tau)^2+b(\tau)^2}}
 = \frac{\sqrt{a(\tau)^2+b(\tau)^2}}{b(\tau)} > 0,
\]
using \eqref{eq:a_eq_bH} again. Finally, for $R = R_m\exp(\hat{w})\in W_m$,
the left-trivialized differential of $\varphi_m$ is $\Theta_L(w)^{-1}$, whose
determinant is $\frac{|w|^2}{2(1-\cos|w|)}>0$ by Lemma~\ref{lem:expdiff}(2).
Hence $\det(DF_{\mathrm{top},m}^L\widetilde{Q}^\top)>0$ everywhere on
$U_{\mathrm{top},m}$.
\end{proof}

\subsection{Four lower charts on \texorpdfstring{$\SO(3)\times(-0.1,0.40)$}{SO(3) x (-0.1,0.40)} via leaf invariants}

On the two open spherical caps $\{n\in S^2 : n_1>-0.9\}$ and
$\{n\in S^2 : n_1<0.9\}$, define explicit smooth sections of the
$\SO(2)$-bundle $A\mapsto n = A^\top e_1 : \SO(3)\to S^2$ (the $\Z/2$-quotient
of the Hopf fibration $S^3\to S^2$, of Euler number $\pm 2$) by
\[
 S_+(n) := \begin{pmatrix}
  n_1 & n_2 & n_3 \\[2pt]
  -n_2 & 1 - \dfrac{n_2^2}{1+n_1} & -\dfrac{n_2 n_3}{1+n_1} \\[8pt]
  -n_3 & -\dfrac{n_2 n_3}{1+n_1} & 1 - \dfrac{n_3^2}{1+n_1}
 \end{pmatrix},
 \qquad
 S_-(n) := \mathrm{diag}(-1,1,-1)\,S_+(-n).
\]
Direct multiplication using $n_1^2+n_2^2+n_3^2=1$ confirms that
$S_+(n)S_+(n)^\top = I_3$ and $S_+(n)^\top e_1 = n$; since $S_+(e_1)=I_3$ and
$\{n_1>-0.9\}$ is connected, $S_+(n)\in\SO(3)$, and likewise
$S_-(n)\in\SO(3)$ with $S_-(n)^\top e_1 = n$. For any $A\in\SO(3)$ with
$n = A^\top e_1$ in the domain of $S_\sigma$ ($\sigma\in\{+,-\}$), the matrix
$A S_\sigma(n)^\top\in\SO(3)$ fixes $e_1$, so there is a unique angle
$\alpha_\sigma(A) = \operatorname{atan2}\bigl((A S_\sigma(n)^\top)_{32},\,(A S_\sigma(n)^\top)_{22}\bigr)\in\R/2\pi\Z$
such that
\begin{equation}\label{eq:decomp}
 A = \exp\bigl(\alpha_\sigma(A)\hat{e}_1\bigr)\,S_\sigma(n).
\end{equation}
Cover $\R/2\pi\Z$ by the two open arcs $I_0 = (-\frac{2\pi}{3},\frac{2\pi}{3})$
(center $a_0=0$) and $I_\pi = (\frac{\pi}{3},\frac{5\pi}{3})$ (center
$a_0=\pi$). For each of the four index pairs $(\sigma,a_0)\in\{+,-\}\times\{0,\pi\}$,
define the open chart domain
\[
 U_{\mathrm{low},(\sigma,a_0)} := \bigl\{(A,\tau)\in\SO(3)\times(-0.1,0.40)
 : \sigma n_1 > -0.9,\; \alpha_\sigma(A)\in I_{a_0}\bigr\},
\]
which is diffeomorphic to the connected product
$\{\sigma n_1>-0.9\}\times I_{a_0}\times(-0.1,0.40)$ via
$(n,\alpha,\tau)\mapsto(\exp(\alpha\hat{e}_1)S_\sigma(n),\tau)$,
and set $c := \alpha_\sigma(A) - a_0 \in (-\frac{2\pi}{3},\frac{2\pi}{3})$.

To construct the chart submersion on $U_{\mathrm{low},(\sigma,a_0)}$, we find
the exact leaf invariants of $\widetilde{V}$ on $\tau\in(-0.1,0.5]$. By
\eqref{eq:Vtil} and \eqref{eq:decomp}, along any integral curve of
$\widetilde{V} = -\cos\theta\,\hat{e}_1 A + \sin\theta\,\partial_\tau$ we
have $\dot{n}=0$, $\dot{c}=-\cos\theta$, and $\dot{\tau}=\sin\theta$. On
$\tau\in(0.1,0.5]$ we have $a(\tau)\equiv 1$, hence
$\tan\theta(\tau) = b(\tau) = \frac{u^2}{c_0}e^{-c_0/u}$ with $u=\tau-0.1$.
Therefore, on $\tau\in(0.1,0.5]$,
\begin{equation}\label{eq:leafinv}
 \frac{d}{ds}\bigl(e^{c_0/u} - c\bigr)
 = -\frac{c_0}{u^2}\,e^{c_0/u}\sin\theta + \cos\theta
 = \cos\theta\left(1 - \frac{c_0}{u^2}\,e^{c_0/u}\tan\theta\right) = 0.
\end{equation}
Thus both $n$ and $e^{c_0/(\tau-0.1)} - c$ are exact leaf invariants on
$(0.1,0.5]$. Define $\tau_0:(-\frac{2\pi}{3},\frac{2\pi}{3})\times(-0.1,0.40)\to\R$
by setting $\tau_0(c,\tau):=\tau$ for $\tau\le 0.1$, and for
$\tau\in(0.1,0.40)$ defining $u_0 = \tau_0(c,\tau)-0.1 > 0$ as the unique
solution of $e^{c_0/u_0} = e^{c_0/u} - c$, explicitly
\begin{equation}\label{eq:tau0}
 \tau_0(c,\tau) := \begin{cases}
  \tau, & \tau\le 0.1, \\[6pt]
  0.1 + \dfrac{u}{1 + \dfrac{u}{c_0}\ln\bigl(1 - c\,e^{-c_0/u}\bigr)}, & \tau\in(0.1,0.40),
 \end{cases}
 \qquad u = \tau - 0.1.
\end{equation}
Finally, define the four lower charts on $U_{\mathrm{low},(\sigma,a_0)}$ by
\[
 F_{\mathrm{low},(\sigma,a_0)}(A,\tau) := \bigl(1 + \tau_0(c,\tau)\bigr)^2\,n \in\R^3.
\]

\begin{lemma}[Lower charts]\label{lem:lower}
The four open sets $U_{\mathrm{low},(\sigma,a_0)}$ cover
$\SO(3)\times(-0.1,0.40)$. On each $U_{\mathrm{low},(\sigma,a_0)}$:
\begin{enumerate}
\item $\tau_0(c,\tau)$ is well defined, strictly greater than $-0.1$, and
$C^\infty$ across $\tau=0.1$;
\item $F_{\mathrm{low},(\sigma,a_0)}$ is a smooth submersion of rank $3$ with
kernel $\R\widetilde{V}$ and positive transverse orientation
$\det\bigl(DF_{\mathrm{low},(\sigma,a_0)}^L\widetilde{Q}^\top\bigr) > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The two caps $\{\sigma n_1>-0.9\}$ cover $S^2$ and the two arcs $I_0,I_\pi$
cover $\R/2\pi\Z$, so the four domains cover $\SO(3)\times(-0.1,0.40)$.

For (1), take $\tau\in(0.1,0.40)$, so $u=\tau-0.1\in(0,0.30)$ and
$\frac{c_0}{u} = \frac{1}{2u} > \frac{5}{3}$. Since $x\mapsto 1+x+\frac{x^2}{2}$
is strictly increasing on $(0,\infty)$ and $e^x > 1 + x + \frac{x^2}{2}$ for
$x>0$, we get
\[
 e^{c_0/u} > 1 + \frac{5}{3} + \frac{25}{18} = \frac{73}{18} > 4.
\]
Using only the elementary bound $\pi < 4$ (from the square circumscribed about
the unit circle), we have $|c| < \frac{2\pi}{3} < \frac{8}{3}$, and
consequently
\[
 e^{c_0/u} - c > \frac{73}{18} - \frac{8}{3} = \frac{25}{18} > 1,
 \qquad
 1 - c\,e^{-c_0/u} > 1 - \frac{8}{3}\cdot\frac{18}{73} = \frac{25}{73} > 0.
\]
Hence $\ln(e^{c_0/u}-c)>0$ and
$1 + \frac{u}{c_0}\ln(1-c e^{-c_0/u}) = \frac{u}{c_0}\ln(e^{c_0/u}-c) > 0$,
so $\tau_0(c,\tau) = 0.1 + c_0/\ln(e^{c_0/u}-c) > 0.1 > -0.1$ is well defined
and smooth on $(0.1,0.40)$. Moreover, rewriting \eqref{eq:tau0} for $u>0$ as
\[
 \tau_0(c,\tau) - \tau = G(c,u,w),
 \qquad
 G(c,u,w) := -\frac{u^2 \ln(1 - c w)}{c_0 + u\ln(1 - c w)},
 \qquad w := e^{-c_0/u},
\]
we have $G(c,u,0)\equiv 0$, so $G(c,u,w) = w\,\widetilde{G}(c,u,w)$ for a
smooth function $\widetilde{G}$ near $w=0$. Because $w = e^{-c_0/u}$ vanishes
to all orders as $u\downarrow 0$, all partial derivatives of
$\tau_0(c,\tau)-\tau$ vanish as $u\downarrow 0$, so $\tau_0$ is $C^\infty$
across $\tau=0.1$.

For (2), implicit differentiation of $e^{c_0/u_0} = e^{c_0/u} - c$ on
$\tau\in(0.1,0.40)$ yields the exact partial derivative
\[
 \partial_\tau \tau_0 = \frac{u_0^2\,e^{c_0/u}}{u^2\,(e^{c_0/u}-c)} > 0,
\]
while on $\tau\le 0.1$ we have $\partial_\tau \tau_0 = 1 > 0$. Since
$1+\tau_0 > 0.9 > 0$, the differential of
$F_{\mathrm{low},(\sigma,a_0)} = (1+\tau_0)^2 n$ maps
$\partial_\tau\in\ker dn$ onto $2(1+\tau_0)(\partial_\tau\tau_0)\,n\ne 0$,
and projects the $2$-dimensional horizontal complement of $\ker dn$
isomorphically onto $n^\perp$ modulo $\R n$. Hence
$F_{\mathrm{low},(\sigma,a_0)}$ has rank $3$ everywhere on
$U_{\mathrm{low},(\sigma,a_0)}$.

By \eqref{eq:leafinv}, $\widetilde{V}$ annihilates $n$ and $e^{c_0/u}-c$ on
$(0.1,0.40)\subset(0.1,0.5]$ (note that $a(\tau)\equiv 1$ is evaluated at the
base coordinate $\tau\in(0.1,0.40)$, regardless of the value of $\tau_0$),
and on $\tau\le 0.1$ we have $F_{\mathrm{low},(\sigma,a_0)} = G_1$ with
$\widetilde{V}=(-n,0)\in\ker DG_1$. Thus
$\ker DF_{\mathrm{low},(\sigma,a_0)} = \R\widetilde{V}$ everywhere.
Consequently, $\det(DF_{\mathrm{low},(\sigma,a_0)}^L\widetilde{Q}^\top)$ is
nowhere zero on the connected product domain $U_{\mathrm{low},(\sigma,a_0)}$.
On $\tau\le 0.1$, where $\theta=0$ and $\widetilde{Q} = A^\top Q_0\mathrm{diag}(A,1)$,
the factorization \eqref{eq:DG1fact} gives
\[
 DF_{\mathrm{low},(\sigma,a_0)}^L\,\widetilde{Q}^\top
 = DG_1^L\,\widetilde{Q}^\top
 = A^\top D_\tau\,(Q_0 Q_0^\top)\,A = A^\top D_\tau A,
\]
whose determinant is $2(1+\tau)^5 > 0$. By connectedness,
$\det(DF_{\mathrm{low},(\sigma,a_0)}^L\widetilde{Q}^\top) > 0$ everywhere on
$U_{\mathrm{low},(\sigma,a_0)}$.
\end{proof}

\subsection{Closed-form transition germs and cocycle verification}

By Lemmas~\ref{lem:upper} and \ref{lem:lower}, the eight open sets
$U_{\mathrm{top},m}$ and $U_{\mathrm{low},(\sigma,a_0)}$ cover
$W = \SO(3)\times(-0.1,1.1)$ with an overlap strip $\tau\in(0.15,0.40)$
between lower and upper charts, and every chart is a smooth submersion of
$\mathcal{L}_{\mathrm{cyl}}$ inducing the same positive transverse
orientation. We display all three families of transition germs explicitly.

\begin{proposition}[Explicit transition germs and cocycle]\label{prop:germs}
Every pairwise transition germ between the eight charts of
$\mathcal{L}_{\mathrm{cyl}}$ lies in $\Gamma_3^{+,\infty}$ and is given in
closed form as follows:
\begin{enumerate}
\item \emph{Upper to upper} ($U_{\mathrm{top},m}\cap U_{\mathrm{top},m'}$):
\[
 \gamma_{(\mathrm{top},m'),\,(\mathrm{top},m)}(w)
 = \varphi_{m'}\bigl(R_m\exp(\hat{w})\bigr) = (\varphi_{m'}\circ\varphi_m^{-1})(w).
\]
\item \emph{Lower to upper and upper to lower} ($U_{\mathrm{low},(\sigma,a_0)}\cap U_{\mathrm{top},m}$,
where $\tau\in(0.15,0.40)$): writing $n = z/|z|$ and $t_0 = \sqrt{|z|}-1 > 0.1$,
\[
 \gamma_{(\mathrm{top},m),\,(\mathrm{low},(\sigma,a_0))}(z)
 = \varphi_m\Bigl(\exp\bigl((a_0 - e^{c_0/(t_0-0.1)})\hat{e}_1\bigr)\,S_\sigma(n)\Bigr).
\]
Conversely, near an overlap point $p$, setting $R = R_m\exp(\hat{w})$ and
$n = R^\top e_1$, and choosing the local smooth real lift $\widetilde{\alpha}(R)$
of $\alpha_\sigma(R)$ anchored at $p$ by
$\widetilde{\alpha}(R(p)) = a_0 - e^{c_0/(t_0(p)-0.1)}$, the inverse
upper-to-lower germ is represented on a neighborhood of $F_{\mathrm{top},m}(p)$ by
\[
 \gamma_{(\mathrm{low},(\sigma,a_0)),\,(\mathrm{top},m)}(w)
 = \left(1.1 + \frac{c_0}{\ln\bigl(a_0 - \widetilde{\alpha}(R)\bigr)}\right)^2 n.
\]
\item \emph{Lower to lower} ($U_{\mathrm{low},(\sigma_1,a_{0,1})}\cap U_{\mathrm{low},(\sigma_2,a_{0,2})}$):
near any overlap point $p$, write $n = z_1/|z_1|$ and
$u_1 = \sqrt{|z_1|} - 1.1 = t_{0,1} - 0.1$, and define
\[
 w(u) := \begin{cases} 0, & u\le 0, \\ e^{-c_0/u}, & u>0, \end{cases}
 \qquad
 T_d(u) := \frac{u}{1 + \frac{u}{c_0}\ln\bigl(1 + d\,w(u)\bigr)}.
\]
The transition germ at $F_{\mathrm{low},(\sigma_1,a_{0,1})}(p)$
is represented on a neighborhood of that value by the smooth closed-form map
\[
 z_1 \longmapsto \bigl(1.1 + T_{d_{21}(n)}(u_1)\bigr)^2 n,
\]
where $d_{21}(n)$ is the local smooth real-valued function of $n$ on a
neighborhood of $n(p)$ determined by $d_{21}(n(q)) = c_1(q)-c_2(q)$ for $q$
near $p$. In particular, for $t_{0,1}(p)<0.1$ ($u_1(p)<0$) this is the
identity germ, whereas at $t_{0,1}(p)=0.1$ ($u_1(p)=0$) it is flat to the
identity across $|z_1|=(1.1)^2$ and nontrivial unless $d_{21}\equiv 0$ near $n(p)$.
\end{enumerate}
(The reverse germs of (1) and (3) are obtained by swapping indices, with
$T_{d_{21}}^{-1} = T_{-d_{21}}$.) These germs satisfy
$\gamma_{\gamma\beta}\circ\gamma_{\beta\alpha} = \gamma_{\gamma\alpha}$
on every triple overlap.
\end{proposition}

\begin{proof}
Item (1) is immediate from $F_{\mathrm{top},m} = \varphi_m\circ F_{\mathrm{top}}$.
For (2), on $\tau\in(0.15,0.40)\subset(0.1,0.5]$ we have
$H(\tau) = e^{c_0/(\tau-0.1)} = e^{c_0/(t_0-0.1)} + c$, and by
\eqref{eq:decomp}, $\alpha_\sigma - H(\tau) = (a_0+c) - (e^{c_0/(t_0-0.1)}+c) = a_0 - e^{c_0/(t_0-0.1)}$,
so
\[
 F_{\mathrm{top}}(A,\tau) = \exp(-H(\tau)\hat{e}_1)\exp(\alpha_\sigma\hat{e}_1)S_\sigma(n)
 = \exp\bigl((a_0 - e^{c_0/(t_0-0.1)})\hat{e}_1\bigr)S_\sigma(n),
\]
giving the forward formula in (2). Conversely, for $R = F_{\mathrm{top}}(A,\tau) = R_m\exp(\hat{w})$
near $R(p)$, we have $R^\top e_1 = n$ (staying in $\{\sigma n_1 > -0.9\}$) and
$\alpha_\sigma(R) \equiv a_0 - e^{c_0/(t_0-0.1)} \pmod{2\pi}$. Choosing the
local smooth real lift $\widetilde{\alpha}(R)$ anchored at $p$ yields
$a_0 - \widetilde{\alpha}(R) = e^{c_0/(t_0-0.1)} > \frac{25}{18} > 1$ near
$R(p)$ (by Lemma~\ref{lem:lower}(1)), whence
$1 + t_0 = 1.1 + c_0/\ln(a_0 - \widetilde{\alpha}(R))$, proving the inverse
formula in (2). For (3), at any overlap point $p$,
$A = \exp(\alpha_{\sigma_1}\hat{e}_1)S_{\sigma_1}(n) = \exp(\alpha_{\sigma_2}\hat{e}_1)S_{\sigma_2}(n)$,
so $\exp((\alpha_{\sigma_1}-\alpha_{\sigma_2})\hat{e}_1) = S_{\sigma_2}(n)S_{\sigma_1}(n)^\top$.
Hence $c_1 - c_2 \equiv (\alpha_{\sigma_1}-\alpha_{\sigma_2}) - (a_{0,1}-a_{0,2}) \pmod{2\pi}$
is locally constant along each Hopf fiber, so on a small neighborhood of $p$
it factors as $d_{21}(n)$ for a smooth real-valued function $d_{21}$ of $n$
near $n(p)$. (Note that $d_{21}$ depends on the local overlap component near
$p$, not on $z_1$ alone: when $\sigma_1=\sigma_2$ and $a_{0,1}\ne a_{0,2}$,
the intersection $I_0\cap I_\pi$ has two disconnected components on which
$d_{21}=\pm\pi$; when $\sigma_1\ne\sigma_2$, writing
$n_2 + i n_3 = \sqrt{1-n_1^2}\,e^{i\varphi}$ on the equatorial band
$-0.9<n_1<0.9$, direct multiplication gives
$S_-(n)S_+(n)^\top = \exp\bigl((\pi-2\varphi)\hat{e}_1\bigr)$, so
$\partial_\varphi d_{21} = \pm 2 \ne 0$ everywhere and the transition angle
winds twice around the equatorial band. In particular, for any two distinct
lower charts, $d_{21}$ never vanishes identically on a neighborhood of $n(p)$,
so the boundary germ at $t_{0,1}(p)=0.1$ is always nontrivial. This
point-dependence is standard for a Haefliger cocycle.)
For $u_1\le 0$ ($\tau\le 0.1$), $w(u_1)=0$ and $T_{d_{21}(n)}(u_1)=u_1$, fixing
$z_1$ identically (both charts equal $G_1$); for $u_1>0$ ($\tau\in(0.1,0.40)$),
both $e^{c_0/u_1}+c_1$ and $e^{c_0/u_2}+c_2$ equal $e^{c_0/(\tau-0.1)}$, so
$e^{c_0/u_2} = e^{c_0/u_1} + d_{21}(n) > \frac{25}{18} > 1$. Dividing by
$e^{c_0/u_1}$ and taking logarithms gives $1 + d_{21}(n)w(u_1) > 0$,
$1 + \frac{u_1}{c_0}\ln(1 + d_{21}(n)w(u_1)) > 0$ at $p$ (and hence on a
neighborhood of $F_{\mathrm{low},(\sigma_1,a_{0,1})}(p)$), and
$u_2 = T_{d_{21}(n)}(u_1)$. By the same flatness argument as in
Lemma~\ref{lem:lower}(1), $T_{d_{21}(n)}(u_1)$ is $C^\infty$ across $u_1=0$
with the full jet of the identity there, and satisfies $T_b\circ T_a = T_{a+b}$
(in particular $T_{d_{21}}^{-1} = T_{-d_{21}}$), giving a $C^\infty$ local
diffeomorphism.

Positivity of the Jacobian determinant of every germ follows from
$\det(DF_\beta^L\widetilde{Q}^\top)>0$ and $\det(DF_\alpha^L\widetilde{Q}^\top)>0$
(Lemmas~\ref{lem:upper} and \ref{lem:lower}), since
$D\gamma_{\beta\alpha} = (DF_\beta^L\widetilde{Q}^\top)(DF_\alpha^L\widetilde{Q}^\top)^{-1}$.
Finally, on every triple overlap $U_\alpha\cap U_\beta\cap U_\gamma$ near
any point $p$, both $\gamma_{\gamma\beta}\circ\gamma_{\beta\alpha}$ and
$\gamma_{\gamma\alpha}$ are germs of local diffeomorphisms satisfying
$F_\gamma = \gamma\circ F_\alpha$ on a neighborhood of $p$; because
$F_\alpha$ is a submersion (hence locally open and surjective onto a
neighborhood of $F_\alpha(p)$), the germ is uniquely determined and the
cocycle identity $\gamma_{\gamma\beta}\circ\gamma_{\beta\alpha} = \gamma_{\gamma\alpha}$
holds identically (on lower--lower--lower overlaps this is also immediate from
$T_b\circ T_a = T_{a+b}$ and $d_{31} = d_{32} + d_{21}$).
\end{proof}

\section{Tubular pullback and exact analytic transversality}\label{sec:tube}

Fix any prescribed radius $\eps>0$, and choose any positive constant
\begin{equation}\label{eq:eta1}
 \eta_1 \in \Bigl(0,\;\frac{0.1}{\eps}\Bigr),
 \qquad\text{so that}\qquad
 r_0 := \eta_1\eps < 0.1.
\end{equation}
Define the smooth tubular map
$\Pi:\SO(3)\times[0,1]\times B_\eps^3(0)\to W$ by
\begin{equation}\label{eq:Pi}
 \Pi(A,\tau,y) := \Bigl(A\exp\bigl(\eta_1\widehat{\widetilde{Q}_A(A,\tau)^\top y}\bigr),\;
 \tau + \eta_1\widetilde{q}_\tau(A,\tau)^\top y\Bigr).
\end{equation}
Since the rows of $\widetilde{Q} = [\widetilde{Q}_A\mid\widetilde{q}_\tau]$
are orthonormal, for every $|y|<\eps$ we have
$|\eta_1\widetilde{Q}_A^\top y|^2 + |\eta_1\widetilde{q}_\tau^\top y|^2 = \eta_1^2|y|^2 < r_0^2 < 0.01$.
In particular, $|\tau'-\tau| < r_0 < 0.1$, where
$\tau' := \tau + \eta_1\widetilde{q}_\tau(A,\tau)^\top y$. Since
$\widetilde{q}_\tau(A,\tau) = 0$ for $\tau\ge 0.9$, we have $\tau' = \tau$
for $\tau\ge 0.9$, while for $\tau\in[0,0.9)$ we have
$\tau'\in(-0.1,1.0)\subset(-0.1,1.1)$. Thus $\Pi$ maps all of
$\SO(3)\times[0,1]\times B_\eps^3(0)$ into $W = \SO(3)\times(-0.1,1.1)$.

We now assemble an explicit framed concordance $\mathcal{C}$ on
$\SO(3)\times[0,1]\times B_\eps^3(0)$ in two overlapping stages: Part~I on
$[0,\frac{5}{8})$ and Part~II on $(\frac{3}{8},1]$.

\subsection{Part I: exact linearization to the Hopf tube (\texorpdfstring{$t\in[0,\frac{5}{8})$}{t in [0, 5/8)})}

For $s\in[0,1]$ and $A\in\SO(3)$ with $n = A^\top e_1$, set
$S_s(A) := A^\top\mathrm{diag}(1+s,1,1)A = I_3 + s\,nn^\top$, and define
$\beta_1(t) := \beta(8t-1)$, $\beta_2(t) := \beta(8t-2)$. On
$\SO(3)\times[0,\frac{5}{8})\times B_\eps^3(0)$, define the single global
chart
\[
 \widetilde{F}_{\mathrm{I}}(A,t,y)
 := \bigl(1-\beta_2(t)\bigr)\,S_{\beta_1(t)}(A)\,y
 + \beta_2(t)\,\frac{1}{\eta_1}\,G_1\bigl(\Pi(A,0,y)\bigr).
\]

\begin{proposition}[Part I: exact analytic transversality]\label{prop:partI}
Under condition \eqref{eq:eta1}, the map $\widetilde{F}_{\mathrm{I}}$
satisfies $D_y\widetilde{F}_{\mathrm{I}}(A,t,y)\in\GL_3^+(\R)$ everywhere
on $\SO(3)\times[0,\frac{5}{8})\times B_\eps^3(0)$. Moreover,
$\widetilde{F}_{\mathrm{I}}(A,t,y) = y$ identically for $t\in[0,\frac{1}{8}]$
and $\widetilde{F}_{\mathrm{I}}(A,t,y) = \eta_1^{-1}G_1(\Pi(A,0,y))$
identically for $t\in[\frac{3}{8},\frac{5}{8})$.
\end{proposition}

\begin{proof}
Write $\Phi_0(y) := \eta_1^{-1}G_1(\Pi(A,0,y))$ for fixed $A\in\SO(3)$ and
$n = A^\top e_1$. Decompose $y = sn + y_\perp$ with $y_\perp\perp n$, and put
$\rho = |y_\perp|$, $\alpha_1 = \eta_1 s$, $\mu = 1+\alpha_1$, and
$\vartheta = \eta_1\rho$. At $\tau=0$ we have $\theta(0)=0$, so
$C_{11}(0) = \hat{e}_1$, $\widetilde{Q}_A(A,0) = A^\top\hat{e}_1 A = \hat{n}$,
and $\widetilde{q}_\tau(A,0) = n$. Hence $\tau' = \alpha_1$ (so $1+\tau'=\mu$)
and $v := \eta_1\widetilde{Q}_A(A,0)^\top y = -\eta_1\hat{n}y = \eta_1(y_\perp\times n)$,
which satisfies $|v| = \vartheta$, $\hat{v}n = -\eta_1 y_\perp$, and
$\hat{v}^2 n = -\vartheta^2 n$. By Rodrigues' formula \eqref{eq:rodrigues},
\[
 \exp(-\hat{v})n
 = n - \frac{\sin\vartheta}{\vartheta}(-\eta_1 y_\perp)
 + \frac{1-\cos\vartheta}{\vartheta^2}(-\vartheta^2 n)
 = \cos\vartheta\,n + \eta_1\sinc(\vartheta)\,y_\perp,
\]
where $\sinc(\vartheta) := (\sin\vartheta)/\vartheta$ ($\sinc 0 = 1$). Thus
\[
 \Phi_0(y) = \frac{\mu^2}{\eta_1}\bigl(\cos\vartheta\,n + \eta_1\sinc(\vartheta)\,y_\perp\bigr).
\]
At any point with $\rho>0$, in the positively oriented orthonormal basis
$(n,\,y_\perp/\rho,\,n\times y_\perp/\rho)$ the map $(s,\rho,\phi)\mapsto\Phi_0$
is spherical coordinates $(R,\vartheta,\phi) = (\mu^2,\eta_1\rho,\phi)$ scaled
by $\eta_1^{-1}$. Differentiating with respect to $(\dot{s},\dot{\rho},\rho\dot{\phi})$
yields
\[
 D\Phi_0(y) = \mathrm{Rot}_\vartheta\,\mathrm{diag}\bigl(2\mu,\,\mu^2,\,\mu^2\sinc\vartheta\bigr),
\]
where $\mathrm{Rot}_\vartheta$ rotates by angle $\vartheta$ in the plane
$\mathrm{span}(n,y_\perp/\rho)$ and fixes $n\times y_\perp/\rho$; by
continuity this formula holds also at $\rho=0$, where $\mathrm{Rot}_0=I_3$
and $D\Phi_0(sn)=\mathrm{diag}(2\mu,\mu^2,\mu^2)$. In particular,
$\det D\Phi_0(y) = 2\mu^5\sinc\vartheta > 0$ since $\mu>1-r_0>0.9$ and
$0\le\vartheta<r_0<0.1<\pi$.

Now examine $D_y\widetilde{F}_{\mathrm{I}}$ across $t\in[0,\frac{5}{8})$:
\begin{itemize}
\item For $t\in[0,\frac{1}{4}]$, $\beta_2(t)=0$, so
$D_y\widetilde{F}_{\mathrm{I}} = S_{\beta_1(t)}(A)$ has eigenvalues
$1+\beta_1(t),1,1\in[1,2]$ and determinant $1+\beta_1(t)>0$; on $[0,\frac{1}{8}]$
we have $\beta_1(t)=0$, so $\widetilde{F}_{\mathrm{I}}(A,t,y)=y$.
\item For $t\in[\frac{1}{4},\frac{3}{8}]$, $\beta_1(t)=1$. Write
$w_0 := 1-\beta_2(t)\ge 0$, $w_1 := \beta_2(t)\ge 0$ ($w_0+w_1=1$), and
$C := \cos\vartheta$. In the same orthonormal basis
$(n,\,y_\perp/\rho,\,n\times y_\perp/\rho)$ we have
$S_1(A) = \mathrm{diag}(2,1,1)$, so
\[
 D_y\widetilde{F}_{\mathrm{I}} = w_0 S_1(A) + w_1 D\Phi_0(y)
 = \begin{pmatrix}
  2w_0 + 2w_1\mu C & -w_1\mu^2\sin\vartheta & 0 \\
  2w_1\mu\sin\vartheta & w_0 + w_1\mu^2 C & 0 \\
  0 & 0 & w_0 + w_1\mu^2\sinc\vartheta
 \end{pmatrix},
\]
whose determinant is
\[
 \det D_y\widetilde{F}_{\mathrm{I}}
 = (w_0 + w_1\mu^2\sinc\vartheta)\Bigl[(2w_0 + 2w_1\mu C)(w_0 + w_1\mu^2 C) + 2w_1^2\mu^3\sin^2\vartheta\Bigr] > 0,
\]
because $w_0,w_1\ge 0$, $w_0+w_1=1$, $\mu>1-r_0>0.9>0$, and
$0\le\vartheta<r_0<0.1<\frac{\pi}{2}$ (so $C>0$ and $\sinc\vartheta>0$). By
continuity this formula holds also at $\rho=0$ ($\vartheta=0$).
\item For $t\in[\frac{3}{8},\frac{5}{8})$, $\beta_2(t)=1$, so
$\widetilde{F}_{\mathrm{I}}(A,t,y)=\Phi_0(y)$ with $\det D\Phi_0(y)>0$.\qedhere
\end{itemize}
\end{proof}

\subsection{Part II: exact determinant factorization and derivative-free transversality}

On $t\in(\frac{3}{8},1]$, define the flat-ended time schedule
\[
 \bar{\tau}(t) := \beta\!\left(4t - \tfrac{5}{2}\right),
\]
so that $\bar{\tau}(t)\equiv 0$ on $(\frac{3}{8},\frac{5}{8}]$ and
$\bar{\tau}(t)\equiv 1$ on $[\frac{7}{8},1]$. Pull back the $8$-chart
foliation $\mathcal{L}_{\mathrm{cyl}}$ of Section~\ref{sec:atlas} along the
map $(A,t,y)\mapsto\Pi(A,\bar{\tau}(t),y)\in W$, obtaining the pulled-back
charts $F_\alpha\circ\Pi(A,\bar{\tau}(t),y)$ on
$\widetilde{U}_\alpha := \{(A,t,y)\in\SO(3)\times(\frac{3}{8},1]\times B_\eps^3(0) : \Pi(A,\bar{\tau}(t),y)\in U_\alpha\}$.

\begin{lemma}[Determinant factorization]\label{lem:detfact}
Let $p=(A,\tau,y)\in\SO(3)\times[0,1]\times B_\eps^3(0)$, set
$v := \eta_1\widetilde{Q}_A(A,\tau)^\top y$, and let $F_\alpha$ be any of the
eight charts of Section~\ref{sec:atlas} with $\Pi(p)\in U_\alpha$. Then
\[
 \det D_y(F_\alpha\circ\Pi)(p)
 = \eta_1^3\,\det\Theta_L(v)\;\det\bigl(DF_\alpha^L\,\widetilde{Q}^\top\bigr)(\Pi(p))\;\mathcal{T}(p),
\]
where, with $N := \mathrm{diag}(\Theta_L(v),1)$,
\[
 \mathcal{T}(p) := \bigl\langle N^{-1}\widetilde{V}(\Pi(p)),\;\widetilde{V}(A,\tau)\bigr\rangle.
\]
\end{lemma}

\begin{proof}
For fixed $(A,\tau)$, the columns of the left-trivialized differential
$D_y\Pi(p)$ are given by $D_y\Pi(p) = N\,\eta_1\widetilde{Q}(A,\tau)^\top$.
For any linear map $L:\R^4\to\R^3$ with $1$-dimensional kernel $\R V'$ and
any two $4\times 3$ matrices $P,P'$ with $\det[P\mid V']\ne 0$, the columns
of $[P\mid V']$ form a basis of $\R^4$, so $P'=PM + V'c^\top$ for unique
$M\in\R^{3\times 3}$ and $c\in\R^3$. Then $LP'=LPM$ and
$\det[P'\mid V'] = \det M\,\det[P\mid V']$, yielding the exterior identity
$\det(LP')\det[P\mid V'] = \det(LP)\det[P'\mid V']$.

Apply this identity to $L = DF_\alpha^L(\Pi(p))$, $V' = \widetilde{V}(\Pi(p))$
(which spans $\ker L$ by Lemmas~\ref{lem:upper} and \ref{lem:lower}),
$P = \widetilde{Q}(\Pi(p))^\top$ (for which
$\det[P\mid V'] = \det\widetilde{F}(\Pi(p))^\top = 1$), and
$P' = D_y\Pi(p) = N\,\eta_1\widetilde{Q}(A,\tau)^\top$:
\begin{align*}
 \det D_y(F_\alpha\circ\Pi)(p)
 &= \det\bigl(DF_\alpha^L\widetilde{Q}^\top\bigr)(\Pi(p))\cdot
 \det\bigl[N\,\eta_1\widetilde{Q}(A,\tau)^\top \;\big|\; \widetilde{V}(\Pi(p))\bigr] \\
 &= \eta_1^3\det N\;\det\bigl(DF_\alpha^L\widetilde{Q}^\top\bigr)(\Pi(p))\cdot
 \det\bigl[\widetilde{Q}(A,\tau)^\top \;\big|\; N^{-1}\widetilde{V}(\Pi(p))\bigr].
\end{align*}
Since $\det N = \det\Theta_L(v)$ and
$[\widetilde{Q}(A,\tau)^\top\mid\widetilde{V}(A,\tau)] = \widetilde{F}(A,\tau)^\top\in\SO(4)$,
the last determinant equals
$\langle N^{-1}\widetilde{V}(\Pi(p)),\,\widetilde{V}(A,\tau)\rangle = \mathcal{T}(p)$.
\end{proof}

\begin{lemma}[Closed form of $\mathcal{T}(p)$]\label{lem:Tclosed}
At $p=(A,\tau,y)\in\SO(3)\times[0,1]\times B_\eps^3(0)$ with $|y|<\eps$, put
$z := Ay = (z_1,z_2,z_3)^\top$, $\rho := \sqrt{z_2^2+z_3^2}$,
$\theta_0 := \theta(\tau)$, $\theta_1 := \theta(\tau')$, and
$\omega := Av = \eta_1\bigl(\sin\theta_0\,z - \cos\theta_0\,(e_1\times z)\bigr)$.
Then $r := |\omega| = \eta_1\sqrt{\sin^2\theta_0\,z_1^2 + \rho^2} < r_0$,
$\tau' = \tau + \eta_1\cos\theta_0\,z_1$, and
\begin{equation}\label{eq:Tclosed}
 \mathcal{T}(p) = \cos\theta_0\,\cos\theta_1\,\bigl(1 - \lambda(r)\,\eta_1^2\rho^2\bigr)
 + \sin\theta_0\,\sin\theta_1,
\end{equation}
where $\lambda(r)$ is given by \eqref{eq:ThetaRinv}.
\end{lemma}

\begin{proof}
Since $C_{11}(\theta_0) = \sin\theta_0\,I_3 + \cos\theta_0\,\hat{e}_1$, we have
$C_{11}(\theta_0)^\top = \sin\theta_0\,I_3 - \cos\theta_0\,\hat{e}_1$, so
\[
 \omega = Av = \eta_1 A\widetilde{Q}_A(A,\tau)^\top y
 = \eta_1 C_{11}(\theta_0)^\top Ay
 = \eta_1\bigl(\sin\theta_0\,z - \cos\theta_0\,(e_1\times z)\bigr).
\]
In particular, $\omega_1 = \eta_1\sin\theta_0\,z_1$, while
$(\omega_2,\omega_3)$ is obtained from $\eta_1(z_2,z_3)$ by the planar
rotation $\begin{pmatrix}\sin\theta_0 & \cos\theta_0 \\ -\cos\theta_0 & \sin\theta_0\end{pmatrix}$
(of angle $\theta_0-\frac{\pi}{2}$), so
$\omega_2^2+\omega_3^2 = \eta_1^2(z_2^2+z_3^2) = \eta_1^2\rho^2$
and $r = |\omega| = \eta_1\sqrt{\sin^2\theta_0\,z_1^2+\rho^2} \le \eta_1|z| < r_0$.
Similarly, $\tau'-\tau = \eta_1\cos\theta_0\,\langle A^\top e_1,y\rangle = \eta_1\cos\theta_0\,z_1$.

Write $\Pi(p) = (A\exp(\hat{v}),\tau')$, so that
$n' := (A\exp(\hat{v}))^\top e_1 = \exp(-\hat{v})A^\top e_1$. Since
$A\hat{v}A^\top = \hat{\omega}$, Lemma~\ref{lem:expdiff}(1) gives
\[
 A\,\Theta_L(v)^{-1}\exp(-\hat{v})\,A^\top
 = \Theta_L(\omega)^{-1}\exp(-\hat{\omega})
 = \bigl(\exp(\hat{\omega})\Theta_L(\omega)\bigr)^{-1}
 = \Theta_R(\omega)^{-1}.
\]
Evaluating $\mathcal{T}(p) = \langle N^{-1}\widetilde{V}(\Pi(p)),\widetilde{V}(A,\tau)\rangle$
using $\widetilde{V}(A,\tau) = (-\cos\theta_0\,A^\top e_1,\sin\theta_0)$ and
$\widetilde{V}(\Pi(p)) = (-\cos\theta_1\,\exp(-\hat{v})A^\top e_1,\sin\theta_1)$
yields
\[
 \mathcal{T}(p) = \cos\theta_0\,\cos\theta_1\,\bigl\langle \Theta_R(\omega)^{-1}e_1,\,e_1\bigr\rangle
 + \sin\theta_0\,\sin\theta_1.
\]
By Lemma~\ref{lem:expdiff}(3),
$\Theta_R(\omega)^{-1} = I_3 - \frac{1}{2}\hat{\omega} + \lambda(r)\hat{\omega}^2$.
Here $(\hat{\omega})_{11} = 0$ and
$(\hat{\omega}^2)_{11} = -(\omega_2^2+\omega_3^2) = -\eta_1^2\rho^2$,
which yields \eqref{eq:Tclosed}.
\end{proof}

\begin{proposition}[Part II: derivative-free fiber-transversality]\label{prop:partII}
Under condition \eqref{eq:eta1}, every pulled-back chart $F_\alpha\circ\Pi$
satisfies $\det D_y(F_\alpha\circ\Pi)(A,\tau,y)>0$ everywhere on
$\SO(3)\times[0,1]\times B_\eps^3(0)$. Consequently, gluing
$\widetilde{F}_{\mathrm{I}}$ on $[0,\frac{5}{8})$ with the pulled-back atlas
$\{F_\alpha\circ\Pi(\cdot,\bar{\tau}(t),\cdot)\}$ on $(\frac{3}{8},1]$ defines
an explicit closed-form $C^\infty$ framed codimension-$3$ foliation
$\mathcal{C}$ on $\SO(3)\times[0,1]\times B_\eps^3(0)$, everywhere transverse
to the $\R^3$-fibers, such that:
\begin{enumerate}
\item on $t\in[0,\frac{1}{8}]$, $\mathcal{C}$ is given by the single chart
$F(A,t,y) = y$;
\item on $t\in[\frac{7}{8},1]$, $\mathcal{C}$ is given by the four $t$-independent
Klein charts $F_m(A,t,y) = \varphi_m\bigl(A\exp(\eta_1\hat{y})\bigr)$ on
the $t$-independent domains $\{A\exp(\eta_1\hat{y})\in W_m\}$ ($m=0,1,2,3$).
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:detfact}, the sign of $\det D_y(F_\alpha\circ\Pi)(p)$
equals the sign of $\mathcal{T}(p)$, because $\eta_1^3>0$,
$\det\Theta_L(v) = \frac{2(1-\cos r)}{r^2}>0$ ($r<r_0<0.1<2\pi$,
Lemma~\ref{lem:expdiff}(2)), and $\det(DF_\alpha^L\widetilde{Q}^\top)(\Pi(p))>0$
(Lemmas~\ref{lem:upper} and \ref{lem:lower}).

To prove $\mathcal{T}(p)>0$ without any bound on the derivative of $\theta$,
observe from Lemma~\ref{lem:expdiff}(3) that $\lambda(r)>0$ and
\[
 0 \le \lambda(r)\,\eta_1^2\rho^2 \le \lambda(r)\,r^2 = \kappa(r) \le \kappa(r_0) < 1,
\]
since $r < r_0 < 0.1 < \pi$. Because $\theta_0,\theta_1\in[0,\frac{\pi}{2}]$,
both $\cos\theta_0\cos\theta_1\ge 0$ and $\sin\theta_0\sin\theta_1\ge 0$. From
\eqref{eq:Tclosed} it follows immediately that
\[
 \mathcal{T}(p) \ge \bigl(1-\kappa(r_0)\bigr)\bigl(\cos\theta_0\cos\theta_1 + \sin\theta_0\sin\theta_1\bigr)
 = \bigl(1-\kappa(r_0)\bigr)\cos(\theta_1-\theta_0).
\]
Since $|\theta_1-\theta_0|\le\frac{\pi}{2}$, we have $\cos(\theta_1-\theta_0)\ge 0$,
with equality if and only if $\{\theta_0,\theta_1\}=\{0,\frac{\pi}{2}\}$. By
Lemma~\ref{lem:abH}(1), $\theta(\tau)=0$ implies $\tau\le 0.1$ and
$\theta(\tau)=\frac{\pi}{2}$ implies $\tau\ge 0.9$, so
$\{\theta_0,\theta_1\}=\{0,\frac{\pi}{2}\}$ would force $|\tau'-\tau|\ge 0.8$,
contradicting $|\tau'-\tau| < r_0 < 0.1$. Therefore $\cos(\theta_1-\theta_0)>0$
and $\mathcal{T}(p)>0$ everywhere on $\SO(3)\times[0,1]\times B_\eps^3(0)$.

It remains to verify the gluing between Part~I and Part~II on the overlap
$t\in(\frac{3}{8},\frac{5}{8})$, and the endpoint charts. On
$t\in(\frac{3}{8},\frac{5}{8})$, we have $\bar{\tau}(t)\equiv 0$, so
$\tau'\in(-0.1,0.1)$. Hence no upper chart $U_{\mathrm{top},m}$ (which
requires $\tau'>0.15$) meets $t\in(\frac{3}{8},\frac{5}{8})$, and every lower
chart $F_{\mathrm{low},(\sigma,a_0)}(\Pi(A,0,y))$ equals $G_1(\Pi(A,0,y))$,
while $\widetilde{F}_{\mathrm{I}}(A,t,y) = \eta_1^{-1}G_1(\Pi(A,0,y))$ by
Proposition~\ref{prop:partI}. Thus on $(\frac{3}{8},\frac{5}{8})$ the
transition germ from $\widetilde{F}_{\mathrm{I}}$ to every lower chart is the
constant positive dilation $z\mapsto\eta_1 z\in\Diff^+(\R^3)$ (compatible
with the identity transition germs between lower charts on $\tau'<0.1$).

Finally, item (1) holds by Proposition~\ref{prop:partI}. For item (2), on
$t\in[\frac{7}{8},1]$ we lie strictly outside the Part~I domain
($t<\frac{5}{8}$), and we have $\bar{\tau}(t)\equiv 1$, hence
$\theta(1)=\frac{\pi}{2}$, $\widetilde{Q}_A(A,1)=I_3$,
$\widetilde{q}_\tau(A,1)=0$, $\tau'=1$, and $H(1)=0$. Thus
$\Pi(A,1,y)=(A\exp(\eta_1\hat{y}),1)$ lies strictly outside the lower-chart
domains ($\tau'<0.40$), and the four pulled-back upper charts restrict on
$[\frac{7}{8},1]$ identically to
$F_{\mathrm{top},m}(\Pi(A,1,y)) = \varphi_m(A\exp(\eta_1\hat{y}))$ on the
$t$-independent open sets $\{A\exp(\eta_1\hat{y})\in W_m\}$.
\end{proof}

\section{Folding reduction and proof of Theorem~\ref{thm:main}}\label{sec:folding}

We now fold the concordance $\mathcal{C}$ of Proposition~\ref{prop:partII}
against its own inversion in $\SO(3)$ to eliminate the exponential map at
$t=1$, and verify the cocycle across the folding seam $t=\frac{1}{2}$ in full.

Set $\Psi_L(A,y) := A\exp(\eta_1\hat{y})\in\SO(3)$. Cover $[0,1]$ by the two
relatively open intervals $J_- := [0,\frac{9}{16})$ and
$J_+ := (\frac{7}{16},1]$, and define two continuous piecewise-linear time
maps $\sigma_-:J_-\to[0,1]$ and $\sigma_+:J_+\to[0,1]$ by
\[
 \sigma_-(t) := \begin{cases} 2t, & t\in[0,\frac{1}{2}], \\ 1, & t\in[\frac{1}{2},\frac{9}{16}), \end{cases}
 \qquad
 \sigma_+(t) := \begin{cases} 1, & t\in(\frac{7}{16},\frac{1}{2}], \\ 2(1-t), & t\in[\frac{1}{2},1]. \end{cases}
\]
Observe that $\sigma_-(t)\in[\frac{7}{8},1]$ for every
$t\in[\frac{7}{16},\frac{9}{16})$ and $\sigma_+(t)\in[\frac{7}{8},1]$ for
every $t\in(\frac{7}{16},\frac{9}{16}]$ (both containing the corner
$t=\frac{1}{2}$ in their interior). By Proposition~\ref{prop:partII}(2),
every chart of $\mathcal{C}$ meeting the collar $[\frac{7}{8},1]$ restricts on
that collar to one of the four Klein charts $\varphi_m\circ\Psi_L$, whose
formula, domain $\{\Psi_L(A,y)\in W_m\}$, and transition germs
$\varphi_{m'}\circ\varphi_m^{-1}$ are all completely independent of the time
parameter. Consequently, the pulled-back charts below are $C^\infty$ across
$t=\frac{1}{2}$ despite the corners of $\sigma_\pm$:
\begin{itemize}
\item On $U_- := \SO(3)\times J_-\times B_\eps^3(0)$, take the pullback of
$\mathcal{C}$ by $(A,t,y)\mapsto(A,\sigma_-(t),y)$: every chart $F$ of
$\mathcal{C}$ yields the chart $F_-(A,t,y) := F(A,\sigma_-(t),y)$.
\item On $U_+ := \SO(3)\times J_+\times B_\eps^3(0)$, take the pullback of
$\mathcal{C}$ by the map $(A,t,y)\mapsto(A^{-1},\sigma_+(t),-Ay)$ (combining
the spatial involution $(A,y)\mapsto(A^{-1},-Ay)$ with the time
reparametrization $\sigma_+$)
\emph{and post-compose every chart on $\R^3$ with $-I_3$}: every chart $F$ of
$\mathcal{C}$ yields the chart
\begin{equation}\label{eq:foldchart}
 F_+(A,t,y) := -F\bigl(A^{-1},\,\sigma_+(t),\,-Ay\bigr),
\end{equation}
with transition germs conjugated by $-I_3$ (still in $\Gamma_3^{+,\infty}$
since conjugation preserves the sign of Jacobian determinants).
\end{itemize}

\begin{lemma}[Seam cocycle lemma at \texorpdfstring{$t=\frac{1}{2}$}{t = 1/2}]\label{lem:seam}
On the entire overlap
$U_-\cap U_+ = \SO(3)\times(\frac{7}{16},\frac{9}{16})\times B_\eps^3(0)$,
the charts of $U_-$ and $U_+$ glue into a smooth transversely oriented
codimension-$3$ foliation satisfying the cocycle identity on all pairwise
and triple overlaps. Specifically, setting $g(A,y) := \Psi_L(A,y) = A\exp(\eta_1\hat{y})$:
\begin{enumerate}
\item Every chart of $U_-$ meeting $U_-\cap U_+$ restricts there to one of the
four charts $F_{-,m}(A,t,y) = \varphi_m(g(A,y))$ on $V_{-,m} := \{g\in W_m\}$,
and every chart of $U_+$ meeting $U_-\cap U_+$ restricts there to one of the
four charts $F_{+,m}(A,t,y) = -\varphi_m(g(A,y)^{-1})$ on
$V_{+,m} := \{g^{-1}\in W_m\}$ ($m=0,1,2,3$).
\item For every $m\in\{0,1,2,3\}$, $V_{+,m} = V_{-,m}$ identically and
\begin{equation}\label{eq:seamrot}
 F_{+,m}(A,t,y) = R_m\,F_{-,m}(A,t,y).
\end{equation}
\item Defining the orientation-preserving diffeomorphisms
$\psi_{-,m} := \varphi_m$ and $\psi_{+,m} := R_m\circ\varphi_m$ on $W_m$,
every chart on $U_-\cap U_+$ has the form
$F_{\delta,m} = \psi_{\delta,m}\circ g$ ($\delta\in\{-,+\}$), every pairwise
transition germ is the orientation-preserving local diffeomorphism
\[
 \gamma_{(\delta_2,m_2),\,(\delta_1,m_1)}
 = \psi_{\delta_2,m_2}\circ\psi_{\delta_1,m_1}^{-1} \in \Gamma_3^{+,\infty},
\]
and every triple overlap satisfies
$\gamma_{(\delta_3,m_3),(\delta_2,m_2)}\circ\gamma_{(\delta_2,m_2),(\delta_1,m_1)}
= \gamma_{(\delta_3,m_3),(\delta_1,m_1)}$ identically.
\end{enumerate}
\end{lemma}

\begin{proof}
For $t\in(\frac{7}{16},\frac{9}{16})$, both $\sigma_-(t)$ and $\sigma_+(t)$
lie in $(\frac{7}{8},1]$, where by Proposition~\ref{prop:partII}(2) every
chart of $\mathcal{C}$ meeting $(\frac{7}{8},1]$ restricts there to one of
the four Klein charts $\varphi_m\circ\Psi_L$.
Computing $\Psi_L$ on the folded arguments gives
\[
 \Psi_L(A^{-1},-Ay) = A^{-1}\exp(-\eta_1\widehat{Ay})
 = A^{-1}\bigl(A\exp(-\eta_1\hat{y})A^{-1}\bigr)
 = \exp(-\eta_1\hat{y})A^{-1} = g^{-1},
\]
which establishes (1).

For (2), recall that each Klein matrix satisfies $R_m = R_m^\top = R_m^{-1}\in\SO(3)$.
Hence
\[
 \tr(R_m^\top g^{-1}) = \tr\bigl((g R_m)^\top\bigr)
 = \tr(g R_m) = \tr(R_m g) = \tr(R_m^\top g),
\]
so $g^{-1}\in W_m \iff g\in W_m$, proving $V_{+,m} = V_{-,m}$. Moreover, if
$g = R_m\exp(\hat{w})\in W_m$ (so $w = \varphi_m(g)$ with $|w|<\pi$), then
\[
 R_m^\top g^{-1} = R_m\exp(-\hat{w})R_m^{-1} = \exp\bigl(-\widehat{R_m w}\bigr).
\]
Since $|R_m w| = |w| < \pi$, taking $\log_{\SO(3)}$ yields
$\varphi_m(g^{-1}) = -R_m w$, and therefore
$F_{+,m}(A,t,y) = -\varphi_m(g^{-1}) = R_m w = R_m\,F_{-,m}(A,t,y)$, proving
\eqref{eq:seamrot}.

For (3), since $\det R_m = +1$ and $\varphi_m$ is an orientation-preserving
diffeomorphism of $W_m$ onto an open ball in $\R^3$, both
$\psi_{-,m} = \varphi_m$ and $\psi_{+,m} = R_m\circ\varphi_m$ are
orientation-preserving diffeomorphisms from $W_m$ onto their images in $\R^3$.
On $U_-\cap U_+$, identity \eqref{eq:seamrot} reads
$F_{\delta,m} = \psi_{\delta,m}\circ g$ for all $\delta\in\{-,+\}$ and
$m\in\{0,1,2,3\}$. Consequently, for any two indices
$(\delta_1,m_1),(\delta_2,m_2)$,
\[
 F_{\delta_2,m_2} = \bigl(\psi_{\delta_2,m_2}\circ\psi_{\delta_1,m_1}^{-1}\bigr)\circ F_{\delta_1,m_1}
\]
with orientation-preserving local transition diffeomorphism
$\gamma_{(\delta_2,m_2),(\delta_1,m_1)} = \psi_{\delta_2,m_2}\circ\psi_{\delta_1,m_1}^{-1}$.
When $\delta_1=\delta_2=-$ this matches the upper-chart transition germs on
$U_-$. When $\delta_1=\delta_2=+$, it agrees with the $(-I_3)$-conjugated
germs on $U_+$: for $x = R_{m_1}\varphi_{m_1}(g) = -\varphi_{m_1}(g^{-1})$
(so $g^{-1} = R_{m_1}\exp(-\hat{x})$ and $g = \exp(\hat{x})R_{m_1}$), both
sides map $x$ to
\begin{align*}
 (-I_3)\circ(\varphi_{m_2}\circ\varphi_{m_1}^{-1})(-x)
 &= -\varphi_{m_2}\bigl(R_{m_1}\exp(-\hat{x})\bigr)
  = \log_{\SO(3)}\bigl((R_{m_2}R_{m_1}\exp(-\hat{x}))^{-1}\bigr) \\
 &= \log_{\SO(3)}\bigl(\exp(\hat{x})R_{m_1}R_{m_2}\bigr)
  = R_{m_2}\log_{\SO(3)}\bigl(R_{m_2}\exp(\hat{x})R_{m_1}\bigr) \\
 &= \bigl(R_{m_2}\circ\varphi_{m_2}\circ\varphi_{m_1}^{-1}\circ R_{m_1}^{-1}\bigr)(x),
\end{align*}
using $R_{m_1}\exp(\widehat{R_{m_1}x}) = \exp(\hat{x})R_{m_1}$ and
$R_{m_2}\log_{\SO(3)}(M) = \log_{\SO(3)}(R_{m_2}M R_{m_2})$, with all
logarithms in the principal branch. Finally, the triple-overlap identity
$(\psi_3\circ\psi_2^{-1})\circ(\psi_2\circ\psi_1^{-1}) = \psi_3\circ\psi_1^{-1}$
holds identically for all eight sign patterns in $\{-,+\}^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix any $\eps>0$ and choose $\eta_1\in(0,0.1/\eps)$. By
Proposition~\ref{prop:partII} and Lemma~\ref{lem:seam}, the glued atlas on
$U_-\cup U_+ = \SO(3)\times[0,1]\times B_\eps^3(0)$ defines a smooth
transversely oriented codimension-$3$ foliation $\mathcal{F}_{\mathrm{fold}}$.
Check fiber-transversality on both halves:
\begin{itemize}
\item On $U_-$, $D_y F_-(A,t,y) = D_y F(A,\sigma_-(t),y)\in\GL_3^+(\R)$ by
Propositions~\ref{prop:partI} and \ref{prop:partII}.
\item On $U_+$, differentiating \eqref{eq:foldchart} with respect to $y$ gives
\[
 D_y F_+(A,t,y) = (-I_3)\,D_y F\bigl(A^{-1},\sigma_+(t),-Ay\bigr)\,(-A)
 = D_y F\bigl(A^{-1},\sigma_+(t),-Ay\bigr)\,A,
\]
so $\det D_y F_+(A,t,y) = \det D_y F(A^{-1},\sigma_+(t),-Ay)\,\det A > 0$
everywhere on $U_+$ (note that $|-Ay| = |y| < \eps$, so $(A^{-1},\sigma_+(t),-Ay)$
stays inside $B_\eps^3(0)$).
\end{itemize}
At the endpoints: on $t\in[0,\frac{1}{16}]$ we have $\sigma_-(t)\in[0,\frac{1}{8}]$,
so the sole chart is $F_-(A,t,y) = y$; on $t\in[\frac{15}{16},1]$ we have
$\sigma_+(t)\in[0,\frac{1}{8}]$, so the sole chart is
$F_+(A,t,y) = -(-Ay) = Ay$.

Finally, define $\mathcal{F}_{\mathrm{ball}}$ as the pullback of
$\mathcal{F}_{\mathrm{fold}}$ by the base inversion
$(A,t,y)\mapsto(A^{-1},t,y)$. Since $y$ is untouched, every chart of
$\mathcal{F}_{\mathrm{ball}}$ still satisfies $D_y F\in\GL_3^+(\R)$
everywhere; on $t\in[0,\frac{1}{16}]$ the sole chart is $y$ ($\mathcal{F}_0$),
and on $t\in[\frac{15}{16},1]$ the sole chart is $A^{-1}y$ ($\mathcal{F}_1$,
whose leaves are $\{(A,Ax)\mid A\in\SO(3)\}$). This proves part~(1) of
Theorem~\ref{thm:main}. Part~(2) follows immediately from
Lemma~\ref{lem:radial} by pulling $\mathcal{F}_{\mathrm{ball}}$ back along
$\widetilde{\rho}_\eps:\R^3\xrightarrow{\sim} B_\eps^3(0)$. Replacing $t$ by
$1-t$ reverses the ends to yield the framed integrable homotopy from
$\mathcal{F}_1$ to $\mathcal{F}_0$.
\end{proof}

\section{An explicit non-Riemannian \texorpdfstring{$\Gamma_3^+$}{Gamma\_3\textasciicircum+}-structure on \texorpdfstring{$S^4$}{S\textasciicircum 4}}\label{sec:S4}

We now prove Corollary~\ref{cor:S4}. Decompose the $4$-sphere as
\[
 S^4 = D_-^4 \;\cup\; \bigl(S^3\times[0,1]\bigr) \;\cup\; D_+^4,
\]
gluing $\partial D_-^4 = S^3$ to $S^3\times\{0\}$ and $\partial D_+^4 = S^3$
to $S^3\times\{1\}$, with open collars extending into
$S^3\times[0,\frac{1}{16})$ and $S^3\times(\frac{15}{16},1]$. Let
$\pi:S^3\to\SO(3)$ be the universal $2$-to-$1$ covering $u\mapsto\Ad_u$,
where $\Ad_u(v) = uv\bar{u}$ on $\operatorname{Im}\HH\cong\R^3$ for unit
quaternions $u\in S^3\subset\HH$.

\begin{proof}[Proof of Corollary~\ref{cor:S4}]
Fix any $\eps>0$ and let $\mathcal{F}_{\mathrm{ball}}$ be the framed
foliation on $\SO(3)\times[0,1]\times B_\eps^3(0)$ constructed in
Theorem~\ref{thm:main}(1). Pulling $\mathcal{F}_{\mathrm{ball}}$ back along
the zero-section immersion (the composite of the double covering
$S^3\times[0,1]\to\SO(3)\times[0,1]$ with the zero-section embedding)
\[
 \iota_0: S^3\times[0,1]\longrightarrow \SO(3)\times[0,1]\times B_\eps^3(0),
 \qquad \iota_0(u,t) := (\Ad_u,\,t,\,0),
\]
produces an explicit smooth $\Gamma_3^+$-structure $\mathcal{H}_{\mathrm{cyl}}$
on $S^3\times[0,1]$ whose charts are $h_\alpha(u,t) := F_\alpha(\Ad_u,t,0)$
and whose transition germs are the germs of the transition diffeomorphisms
$\gamma_{\beta\alpha}$ of $\mathcal{F}_{\mathrm{ball}}$ along the zero
section. (Pulling back a Haefliger structure along a non-transverse map
$\iota_0$ is always valid, since the transition germs are carried as part of
the cocycle data even when the pulled-back charts $h_\alpha$ are no longer
submersions.)

Examine the two boundary collars of $\mathcal{F}_{\mathrm{ball}}$:
\begin{itemize}
\item On $t < \frac{3}{16}$ (where $\sigma_-(t) = 2t < \frac{3}{8}$), no
Part~II chart of $\mathcal{C}$ meets the slice, so the atlas of
$\mathcal{F}_{\mathrm{ball}}$ consists solely of the single chart
$F_0(A,t,y) = \widetilde{F}_{\mathrm{I}}(A^{-1},2t,y)$, which reduces to
$F_0(A,t,y) = y$ on $t\in[0,\frac{1}{16}]$. Thus on $S^3\times[0,\frac{1}{16})$
the structure $\mathcal{H}_{\mathrm{cyl}}$ has the single constant chart
$h_0(u,t)\equiv 0\in\R^3$.
\item Similarly, on $t > \frac{13}{16}$ (where $\sigma_+(t) = 2(1-t) < \frac{3}{8}$),
the atlas of $\mathcal{F}_{\mathrm{ball}}$ consists solely of the single
folded Part~I chart $F_1(A,t,y) = -\widetilde{F}_{\mathrm{I}}(A,2(1-t),-A^{-1}y)$,
which reduces to $F_1(A,t,y) = A^{-1}y$ on $t\in[\frac{15}{16},1]$. Thus on
$S^3\times(\frac{15}{16},1]$ the structure $\mathcal{H}_{\mathrm{cyl}}$ has
the single constant chart $h_1(u,t)\equiv 0\in\R^3$.
\end{itemize}
Now cap off the cylinder by attaching the trivial constant-map
$\Gamma_3^+$-structure on $D_-^4$ (one chart $h_-\equiv 0$, glued to the
sole collar chart $h_0$ on $S^3\times[0,\frac{1}{16})$ by choosing the
identity germ $\mathrm{id}_{\R^3}$) and the trivial constant-map
$\Gamma_3^+$-structure on $D_+^4$ (one chart $h_+\equiv 0$, glued to the
sole collar chart $h_1$ on $S^3\times(\frac{15}{16},1]$ by choosing the
identity germ $\mathrm{id}_{\R^3}$). Because each cap overlaps only a single
cylinder chart ($h_0$ or $h_1$), no new triple-overlap conditions arise, so
this yields a well-defined explicit closed-form smooth $\Gamma_3^+$-structure
$\mathcal{H}_{S^4}$ on $S^4$.

To compute $p_1(N\mathcal{H}_{S^4})$, recall that in each chart $\alpha$ of
$\mathcal{F}_{\mathrm{ball}}$, the global vertical framing
$(\partial_{y_1},\partial_{y_2},\partial_{y_3})$ of
$N\mathcal{F}_{\mathrm{ball}}$ is represented in the chart target frame by
the matrix $D_y F_\alpha|_{y=0}\in\GL_3^+(\R)$. Over
$S^3\times[0,\frac{1}{16})$ we have $D_y F_0|_{y=0} = I_3$, so the global
vertical trivialization of $N\mathcal{H}_{\mathrm{cyl}}$ extends identically
over $D_-^4$ to match the standard target frame of $h_-$. Over $D_+^4$, the
normal bundle $N\mathcal{H}_{S^4}$ is trivialized by the standard target
frame of $h_+$, which on $S^3\times(\frac{15}{16},1)$ coincides with the
target frame of $F_1(\Ad_u,t,y) = \Ad_u^{-1}y$ (via the identity gluing
germ). Consequently, on the equatorial overlap $S^3\times(\frac{15}{16},1)$,
the transition matrix from the global trivialization over
$D_-^4\cup(S^3\times[0,1))$ to the chart trivialization over $D_+^4$ is the
clutching map
\[
 u \longmapsto D_y F_1(\Ad_u,t,0) = \Ad_u^{-1} = \Ad_{\bar{u}} : S^3\longrightarrow\SO(3).
\]
Thus $N\mathcal{H}_{S^4}\cong\ad(P)$, the adjoint $\R^3$-bundle of the
principal $\SU(2)$-bundle $P\to S^4$ with clutching function
$u\mapsto\bar{u}:S^3\to\SU(2)$. Since $u\mapsto\bar{u}$ has degree $-1$, the
associated rank-$2$ complex vector bundle $E\to S^4$ has $c_1(E)=0$ and
$\langle c_2(E),[S^4]\rangle = \mp 1$ (since $c_2(E)=e(E_\R)$ by
\cite[\S14]{MS}, and the Euler number of an $\SU(2)$-bundle over $S^4$ equals
up to orientation sign the degree of its clutching map; cf.\ \cite[\S9,\,\S12]{MS}). Complexifying the adjoint
representation gives $\ad(P)\otimes_\R\C \oplus \underline{\C} \cong \End_\C(E) \cong E\otimes E^*$.
Applying the splitting principle formally to $E = L_1\oplus L_2$ with
$x_1+x_2 = c_1(E) = 0$ and $x_1 x_2 = c_2(E)$ yields
\[
 c(E\otimes E^*) = (1+x_1-x_2)(1+x_2-x_1)
 = 1 - (x_1-x_2)^2
 = 1 - \bigl((x_1+x_2)^2 - 4x_1 x_2\bigr)
 = 1 + 4c_2(E).
\]
Hence $c_2(\ad(P)\otimes_\R\C) = 4c_2(E)$, and by \cite[\S15]{MS}
\[
 p_1\bigl(N\mathcal{H}_{S^4}\bigr)
 = -c_2\bigl(\ad(P)\otimes_\R\C\bigr)
 = -4c_2(E),
\]
so $\langle p_1(N\mathcal{H}_{S^4}),[S^4]\rangle = \pm 4 \ne 0$.

By Pasternack's vanishing theorem for Riemannian Haefliger structures
\cite{Pasternack} (see \cite[Theorem~3.1]{Riemannian} for the formulation
directly on $B\mathrm{R}\Gamma_q^+$), the real characteristic map
$\nu^*:H^\ell(B\SO(q);\R)\to H^\ell(B\mathrm{R}\Gamma_q^+;\R)$ is trivial
for all $\ell > q$. For $q=3$ we have $\deg p_1 = 4 > 3$, whereas the image
of $p_1(N\mathcal{H}_{S^4})$ in $H^4(S^4;\R)$ is nonzero because
$\langle p_1(N\mathcal{H}_{S^4}),[S^4]\rangle = \pm 4 \ne 0$. Hence no $\Gamma_3^+$-structure concordant to $\mathcal{H}_{S^4}$ is
Riemannian; in particular, $\mathcal{H}_{S^4}$ admits no transverse
Riemannian metric.
\end{proof}

\begin{remark}
While Pasternack's theorem gives the global proof of non-Riemannianity for
$\mathcal{H}_{S^4}$, the underlying line foliation $\mathcal{L}_{\mathrm{cyl}}$
is already visibly non-Riemannian locally along the transition surface
$\tau=0.1$. Indeed, fix any $n_0\in S^2$ and follow the closed Hopf circle
$L_0 = \{\tau=0.1,\; A^\top e_1 = n_0\}$ once around in the lower charts:
a smooth representative $h$ of the holonomy germ at $z_0 = (1.1)^2 n_0$ fixes
every point on the inner side $|z|\le (1.1)^2$ (including the boundary
$\tau=0.1$), whereas on $|z|>(1.1)^2$ near $z_0$
(corresponding to $\tau>0.1$) the chart coordinate $e^{c_0/(t_0-0.1)}$ (where
$t_0=\sqrt{|z|}-1$) shifts by $\pm 2\pi$ because
$e^{c_0/(\tau-0.1)} - \alpha_\sigma$ is constant along leaves, so
$h(z)\ne z$ there. Since $h$ is smooth (represented near $z_0$ by
$z\mapsto(1.1+T_{\pm 2\pi}(u))^2(z/|z|)$ with $u=\sqrt{|z|}-1.1$, by
Proposition~\ref{prop:germs}(3)) and fixes every point of $\{|z|\le (1.1)^2\}$
accumulating at $z_0$,
we have $h(z_0)=z_0$ and $Dh(z_0)=I_3$. Because a local Riemannian isometry
fixing a point with identity differential must be the identity on a connected
neighborhood, $\mathcal{L}_{\mathrm{cyl}}$ admits no transverse Riemannian
metric near $L_0$. (By contrast, on $\tau>0.1$ alone the same formula
$F_{\mathrm{top}}(A,\tau)=\exp(-H(\tau)\hat{e}_1)A$ defines a smooth
submersion $\SO(3)\times(0.1,1.1)\to\SO(3)$ with kernel $\R\widetilde{V}$,
which pulls back a bi-invariant metric on $\SO(3)$ to a transverse Riemannian
metric.) We also
reiterate that $\mathcal{H}_{S^4}$ is a Haefliger structure rather than a
foliation: on $D_\pm^4$ the charts are constant maps, not submersions, and
no genuine codimension-$3$ foliation can exist on $S^4$ since $\chi(S^4)=2$.
\end{remark}

\section{Structural obstructions in codimension three}\label{sec:nogo}

We close with two elementary obstructions illustrating why the codimension-$3$
construction must be non-Riemannian and why simple immersion or
boundary-transverse flow strategies fail over $\SO(3)$.

\begin{proposition}[Impossibility of base immersions and Riemannian concordances]\label{prop:nogoA}
\leavevmode
\begin{enumerate}
\item No closed $3$-manifold $M^3$ admits a smooth immersion into $\R^3$.
\item No Riemannian smooth framed concordance---that is, a smooth
codimension-$3$ foliation $\mathcal{F}$ on $\SO(3)\times[0,1]\times B_\eps^3(0)$
with $D_y F_\alpha\in\GL_3^+(\R)$ everywhere, restricting identically to
$\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$ near $t=1$, that admits a
transverse Riemannian metric (with no restriction on the metric at the
endpoints)---can exist.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), an immersion $f:M^3\looparrowright\R^3$ between $3$-manifolds is a
local diffeomorphism, hence an open map. Since $M^3$ is compact and nonempty,
$f(M^3)$ would be a nonempty subset of $\R^3$ that is both compact (hence
closed) and open, contradicting the connectedness of $\R^3$.
For (2), given any Riemannian smooth framed concordance $\mathcal{F}$ on
$\SO(3)\times[0,1]\times B_\eps^3(0)$ restricting to $\mathcal{F}_0$ near
$t=0$ and $\mathcal{F}_1$ near $t=1$, pulling back its zero-section
$\Gamma_3^+$-structure along $S^3\to\SO(3)$ and capping off $D_\pm^4$ with
constant maps $h_\pm\equiv 0$ (each endowed with the germ at $0\in\R^3$ of
the transverse metric from the corresponding collar chart) yields a smooth
Riemannian $\Gamma_3^+$-structure on $S^4$ whose normal bundle has
clutching map $\Ad_u^{-1}$ and $p_1=\pm 4\ne 0$, contradicting Pasternack's
vanishing theorem \cite{Pasternack,Riemannian}.
\end{proof}

\begin{proposition}[Impossibility of a boundary-transverse line field]\label{prop:nogoB}
There is no smooth nowhere-vanishing vector field $X$ on $\SO(3)\times[0,1]$,
everywhere transverse to the slices $\SO(3)\times\{t\}$, whose holonomy
transport from $t=0$ to $t=1$ carries the left-invariant frame
$(A\hat{e}_1,A\hat{e}_2,A\hat{e}_3)$ at $t=0$ to the right-invariant frame
$(\hat{e}_1 A,\hat{e}_2 A,\hat{e}_3 A)$ at $t=1$.
\end{proposition}

\begin{proof}
Suppose such a vector field $X$ existed. By connectedness, $dt(X)$ has
constant sign; replacing $X$ by $-X$ if necessary and rescaling by
$dt(X)^{-1}$ yields a smooth vector field $\widetilde{X}$ with
$dt(\widetilde{X})\equiv 1$ on the compact manifold $\SO(3)\times[0,1]$. Its
flow defines a smooth isotopy of diffeomorphisms $\varphi_t:\SO(3)\to\SO(3)$
with $\varphi_0 = \mathrm{id}$. Let $d\varphi_t^L:\SO(3)\to\GL_3^+(\R)$ be
the left-trivialized differential defined by
$d(\varphi_t)_A(A\hat{v}) = \varphi_t(A)\widehat{d\varphi_t^L(A)v}$. At $t=0$,
$d\varphi_0^L = \mathrm{const}_{I_3}$ is the constant map to $I_3$. At $t=1$,
writing $\varphi = \varphi_1$, the hypothesis that $\varphi$ carries the
left-invariant frame at $A$ to the right-invariant frame at $\varphi(A)$
states that
\[
 \varphi(A)\,\widehat{d\varphi^L(A)v}
 = \hat{v}\,\varphi(A)
 = \varphi(A)\bigl(\varphi(A)^{-1}\hat{v}\varphi(A)\bigr)
 = \varphi(A)\,\widehat{\varphi(A)^{-1}v}
\]
for all $A\in\SO(3)$ and $v\in\R^3$, so $d\varphi^L(A) = \varphi(A)^{-1}\in\SO(3)$.
Since $\GL_3^+(\R)$ deformation retracts onto $\SO(3)$, the family
$t\mapsto d\varphi_t^L$ gives a homotopy in $[\SO(3),\SO(3)]$ from
$\mathrm{const}_{I_3}$ to $A\mapsto\varphi(A)^{-1}$. Because $\varphi$ is
homotopic to $\mathrm{id}_{\SO(3)}$, $A\mapsto\varphi(A)^{-1}$ is homotopic
to the inversion map $\iota(A)=A^{-1}$. However, $\iota$ induces the identity
on $\pi_1(\SO(3))\cong\Z/2\Z$ (and $-\mathrm{id}$ on $\pi_3(\SO(3))\cong\Z$),
whereas $\mathrm{const}_{I_3}$ induces the zero map, a contradiction.
\end{proof}

\begin{remark}
Heuristically, Proposition~\ref{prop:nogoB} motivates why our turning line
field $\widetilde{V}$ of Section~\ref{sec:linefield} is chosen tangent to the
slice $\SO(3)\times\{0\}$ at $\tau=0$ rather than remaining transverse to
every slice: the tube map $\Pi$ resolves this tangency by stepping into
$\SO(3)\times(-0.1,1.1)$ along the normal bundle $\widetilde{Q}$, and Part~I
smoothly bridges the horizontal product foliation to the radial Hopf tube
$G_1\circ\Pi(\cdot,0,\cdot)$.
\end{remark}

\end{document}